%% file: main.tex
\documentclass[10pt,twocolumn,letterpaper]{article}
\usepackage[top=0.95in,bottom=1.0in,left=0.82in,right=0.82in,columnsep=0.3in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{textcomp}
\usepackage{microtype}
\DisableLigatures[<,>]{encoding = T1, family = tt*}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{titlesec}
\usepackage{caption}
\usepackage[hyphens]{url}
\definecolor{linkc}{rgb}{0.0,0.36,0.52}
\usepackage[colorlinks=true,linkcolor=linkc,citecolor=linkc,urlcolor=linkc,
  pdftitle={Randomized Integer Allocations and Minimax Part-Count Variation},
  pdfauthor={Ember Arlynx},
  pdfsubject={Version 0.2.0 (2026-12-26)}]{hyperref}
\input{figures/preamble}

\titleformat{\section}{\Large\bfseries\raggedright}{\thesection}{0.8em}{}
\titleformat{\subsection}{\large\bfseries\raggedright}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .6ex minus .2ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .5ex minus .2ex}{0.8ex}
\setlist{nosep,leftmargin=1.6em}
\newtheoremstyle{result}{0.9ex}{0.6ex}{}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{result}
\newtheorem{res}{Result}

\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbf{E}}
\newcommand{\eps}{\varepsilon}
\newcommand{\clip}[1]{\bigl[#1\bigr]_{0}^{1}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ce}[1]{\lceil #1\rceil}
\newcommand{\lean}[1]{{\small\ttfamily\begingroup\def\_{\char`\_\allowbreak}#1\endgroup}}
\newcommand{\tl}[1]{{\ttfamily\begingroup\def\_{\char`\_\allowbreak}\def\.{.\allowbreak}#1\endgroup}}
\newcommand{\para}[1]{\smallskip\noindent\textbf{#1}\quad}
\newcommand{\RR}{\raggedright\arraybackslash}

\newcommand{\rpart}[1]{\par\smallskip\noindent\emph{#1}\ }
\newenvironment{leanbox}{\par\smallskip\noindent\begin{minipage}{\linewidth}\hrule height .3pt
  \vskip3pt\fontsize{6.6}{8.0}\selectfont\ttfamily\raggedright\parindent=0pt
  \hyphenpenalty=10000\relax\noindent\ignorespaces}
  {\par\vskip3pt\hrule height .3pt\end{minipage}\par\smallskip}
\input{allocation-theorems}
\input{axioms}

\begin{document}

\twocolumn[{%
\begin{center}
{\LARGE\bfseries Randomized Integer Allocations and\\[0.25ex] Minimax Part-Count Variation\par}
\vspace{1.6ex}
{\large Ember Arlynx\par}
\vspace{0.3ex}
{\small \texttt{ember@ember.software} \quad$\cdot$\quad ORCID 0009-0002-3750-9516\par}
\vspace{0.2ex}
{\small Version 0.2.0, 26 December 2026 (version 0.1.0:
 \href{https://doi.org/10.5281/zenodo.25666321}{doi:10.5281/zenodo.25666321})\par}
\vspace{0.2ex}
{\small \emph{IACR AI Policy: Predominantly AI-generated work}\par}
\end{center}
\vspace{0.6ex}
{\small\noindent\textbf{Abstract.}\quad
\input{abstract}\par}
\vspace{2.5ex}
}]

\section{Introduction}\label{sec:intro}

A payer holds a budget of $B$ units and has to cut it into indivisible parts before learning who is owed what.
Afterwards a \emph{demand vector} arrives, one non-negative integer amount for each of $r$ recipients, with the
amounts summing to $B$, and the payer hands every part whole to one recipient so that each receives exactly its
amount. Coins of fixed denomination in an electronic-cash wallet~\cite{chaum1983blind,okamoto1992universal} and
stock that is packed before the orders are known~\cite{jones2019generating} have this form. Which multisets of
parts can pay every demand vector, and how few parts suffice, is
known~\cite{pattshamir2000exact,jones2019generating}.

This paper is about what a recipient learns from the parts it is handed. Take $r = 3$ recipients and $B = 4$.
Four parts of one unit pay every demand vector, and so do the three parts $\{2, 1, 1\}$. With units, a recipient
owed $v$ receives $v$ parts whatever the others are owed. With $\{2, 1, 1\}$ this fails. At the demand vector
$(2, 1, 1)$ the two recipients owed~1 take the two units, so the recipient owed~2 receives the part of size two,
which is one part. At $(2, 2, 0)$ only one of the two recipients owed~2 can have that part, and the other receives
the two units, which is two parts. A recipient who is owed~2 and counts two parts therefore knows that the demand
vector is not $(2, 1, 1)$. The payer can randomize. If a fair coin decides at $(2, 2, 0)$, a recipient owed~2
expects $3/2$ parts there and one part at $(2, 1, 1)$, a difference of $1/2$. Giving the two to the first
recipient at $(2, 2, 0)$ removes the difference for that recipient and raises it to one for the second. No way of
assigning three parts makes the largest such difference, over the recipients and the pairs of demand vectors in
which a recipient is owed the same amount, smaller than $1/2$ (Section~\ref{sec:lower}).

Two quantities are traded against each other. The \emph{compression} $d = B - m$ of a multiset of $m$ parts is
the number of parts that it saves against $B$ units. The \emph{variation} of a randomized way of assigning the
parts is the largest difference, over a recipient and two demand vectors in which that recipient is owed the same
amount, between the expected numbers of parts that it receives; a stronger form replaces the difference of
expectations by the 1-Wasserstein distance between the two laws of the number of parts. The randomization may be
chosen separately for every demand vector. We ask for the least variation that a multiset of compression $d$ can
have, and answer as follows.
\begin{itemize}
\item \emph{A lower bound for every multiset.} For $r \ge 3$ recipients and $B > r$, every multiset of $B - d$
  parts that pays every demand vector, with parts of any sizes, and every randomized assignment have variation
  at least \mbox{$d / (2\ce{(B-r)/(r-2)})$} (Section~\ref{sec:lower}).
\item \emph{A matching construction.} If $r - 2$ divides $B - r$ and $2d \le B - r$, the bound is attained by $d$
  parts of size two and $B - 2d$ parts of size one. Each recipient's expected number of twos is kept in an
  interval that depends on its own amount alone, and one uniform random number per demand vector turns the
  expectations into an assignment. The 1-Wasserstein distance attains the same value
  (Section~\ref{sec:upper}). A second family, even $r$ with $r - 2$ dividing $B - r + 1$ and $2d \le B - r + 1$, is
  settled by the same construction with other intervals (Section~\ref{sec:beyond}).
\item \emph{Limits of both.} For $r = 5$, $B = 9$ and $d \in \{1, 2\}$ the optimum is $2d/7$, above the bound
  $d/4$. For $r = 3$, $B = 10$ and $d = 4$, twos and ones cannot go below $1/2$, and $\{3, 2, 2, 1, 1, 1\}$ is the
  only multiset of six parts that attains the bound $2/7$ (Section~\ref{sec:beyond}).
\end{itemize}
For three recipients the first family is every $B \ge 4$, and the optimum is $d/(2(B-3))$ whenever
$2d \le B - 3$: with a budget of seven, saving one part costs a variation of $1/8$ and saving two costs $1/4$.
Appendix~\ref{app:lp} gives the optimum of the variation in mean for every admissible $d$, for three recipients up to
$B = 13$ and for four to six recipients in smaller ranges: 75 values, each with an allocation rule that attains it and
a dual certificate for every multiset. Section~\ref{sec:proved} states these results as Results~\ref{res:lower}
to~\ref{res:table}, with their assumptions and scope. Lean~4~\cite{demoura2021lean4} checks all of them, for allocation
rules with arbitrary probabilities.

\section{Model and minimax objective}\label{sec:model}

\para{Parts, demand vectors, assignments.} Fix the number $r$ of recipients and the budget $B$. A multiset $P$ of
$m$ positive integers with sum $B$ is a multiset of \emph{parts}, and $d = B - m$ is its compression. A demand
vector is an $x = (x_1, \dots, x_r) \in \N^r$ with $x_1 + \dots + x_r = B$. An
\emph{assignment} gives every part of $P$ to one recipient. It \emph{pays} $x$ if the parts given to recipient $i$
sum to $x_i$, for every $i$. We call $P$ \emph{generating} if every demand vector is paid by some assignment, the
term of Jones and Carlsson~\cite{jones2019generating}; for $r = 2$ these are the complete partitions of
Park~\cite{park1998complete}.

\para{Generating multisets are known.} Write the parts in increasing order, $p_1 \le \dots \le p_m$. Then $P$ is
generating for $r$ recipients if and only if
\begin{equation}\label{eq:criterion}
  (r - 1)\,(p_j - 1) \;\le\; p_1 + \dots + p_{j-1} \qquad\text{for every } j,
\end{equation}
which is the characterization of Patt-Shamir, Tsiounis and Frankel~\cite{pattshamir2000exact} for $r - 1$ exact
payments from a set of coins, the last recipient taking what remains. We use two consequences. A generating
multiset with a part larger than one has at least $r - 1$ parts of size one. And $d \ge 1$ parts of size two with
$B - 2d$ of size one are generating exactly when $2d \le B - r + 1$. In the example, $\{2, 1, 1\}$ satisfies
\eqref{eq:criterion} for $r = 3$ because $2 \cdot (2 - 1) \le 1 + 1$, and no multiset of two parts does.

If $B \le r$, the demand vector with $B$ ones is paid by units only, so $d = 0$. If $r = 2$, a recipient's amount
determines the demand vector and there is nothing to compare. From here on $r \ge 3$ and $B > r$, and we abbreviate
\[
  n \;=\; \left\lceil \frac{B - r}{r - 2} \right\rceil .
\]

\para{Allocation rules and the recipient's observation.} An \emph{allocation rule} $\rho$ for $P$ gives, for every
demand vector $x$, a probability law $\rho_x$ on the assignments that pay $x$. Nothing relates $\rho_x$ to
$\rho_{x'}$ for $x \ne x'$: the payer sees the whole demand vector before choosing. Under $\rho_x$ the
\emph{part count} $C_i$, the number of parts given to recipient $i$, is a random variable. Recipient $i$ observes
its amount $x_i$ and its part count $C_i$.

\para{Variation.} Write $x \sim_i x'$ if $x_i = x'_i$. The \emph{variation in mean} of $\rho$ is
\[
  \eps(\rho) \;=\; \max_{i}\ \max_{x \sim_i x'}\ \bigl|\E_x C_i - \E_{x'} C_i\bigr| ,
\]
where $\E_x$ is the expectation under $\rho_x$. The \emph{variation in 1-Wasserstein distance}, $\eps_W(\rho)$, is
the same maximum of $W_1(\mu, \mu')$ for the laws $\mu$ and $\mu'$ of $C_i$ under $\rho_x$ and $\rho_{x'}$, where
$W_1(\mu, \mu')$ is the least value of $\E|X - X'|$ over all pairs of random variables with $X$ distributed as
$\mu$ and $X'$ as $\mu'$~\cite{villani2009optimal}. Every such pair has $|\E X - \E X'| \le \E|X - X'|$, so
\begin{equation}\label{eq:meanw}
  \eps(\rho) \;\le\; \eps_W(\rho).
\end{equation}
Lower bounds are therefore stated for $\eps$ and constructions for $\eps_W$. For integer-valued $X$ and $X'$ also
$\Pr[X \ne X'] \le \E|X - X'|$, so $\eps_W(\rho)$ bounds the total variation distance between the two laws of the
count as well. A compression $d$ is \emph{admissible} if some generating multiset has $B - d$ parts. For an
admissible $d$, the optimum $\eps^*(B, r, d)$ is the least $\eps(\rho)$ over all generating multisets $P$ of
$B - d$ parts and all allocation rules $\rho$ for $P$, and $\eps^*_W(B, r, d)$ is the least $\eps_W(\rho)$.

\para{Savings.} The quantity to follow is the \emph{saving} $S_i = x_i - C_i$ of recipient $i$: a part of size $p$
contributes $p - 1$ to the saving of whoever receives it. Three facts hold for every multiset of positive parts
and every assignment that pays $x$.
\begin{enumerate}[label=(S\arabic*),leftmargin=2.4em]
\item\label{s:sum} $S_i \ge 0$ for every $i$, and $S_1 + \dots + S_r = B - m = d$.
\item\label{s:small} If $x_i \le 1$ then $S_i = 0$: amount~0 is paid by no part and amount~1 by one unit.
\item\label{s:same} If $x \sim_i x'$ then $\E_x C_i - \E_{x'} C_i = \E_{x'} S_i - \E_x S_i$.
\end{enumerate}
For twos and ones, $S_i$ is the number of twos that recipient $i$ receives, and the sizes of its parts are
determined by $x_i$ and $C_i$; the count is then everything that the recipient sees of the assignment.

\begin{figure*}[t]
\centering
\input{figures/chain}
\caption{The chain of Section~\ref{sec:lower} for $r = 3$ and $B = 7$. Each point is a demand vector, drawn at the
height of the first recipient's expected saving under the rule of Section~\ref{sec:upper} for $d = 2$. A solid
segment joins two vectors with the same first amount. A dashed segment joins two vectors with the same last
amount; there the first recipient's saving moves by exactly what the last recipient's does, in the opposite
direction, because the middle recipient is owed 0 or 1 and saves nothing. The two grey segments are free: a recipient owed~1 saves nothing. The
saving rises by $d = 2$ over the eight black segments, so one of them rises by at least $1/4$.}\label{fig:chain}
\end{figure*}

\para{The example for the next two sections.} Let $r = 3$, $B = 7$ and $P = \{2, 2, 1, 1, 1\}$, so $m = 5$,
$d = 2$ and $n = 4$. The demand vector $(2, 2, 3)$ is paid by giving one two to the first recipient and the other
two with one unit to the third, which leaves two units for the second. The part counts are $(1, 2, 2)$ and the
savings $(1, 0, 1)$. Giving the first two to the second recipient instead exchanges the roles of the first two
recipients, and giving one two to each of them leaves three units for the third, with savings $(1, 1, 0)$. An
allocation rule chooses a probability for each of the three.

\section{Lower bound by demand-chain telescoping}\label{sec:lower}

This section shows that no multiset of compression $d$ and no allocation rule can keep the variation below
$d/(2n)$. Units are passed from one recipient to another along a chain of demand vectors, and $2n$ is the number
of comparisons along the chain that are not free.

\para{Why the count must vary.} By~\ref{s:small}, a recipient owed 0 or 1 saves nothing. In a demand vector in
which all recipients but the first and the last are owed 0 or 1, these two therefore share the whole compression:
$S_1 + S_r = d$ by~\ref{s:sum}, and whatever one of them gains the other loses. If the first is owed~1 it saves
nothing and the last saves $d$; if the last is owed~1 it is the other way round. Units can be moved from the last
recipient to the first by way of the $r - 2$ recipients in between, a few at a time, in such a way that each move
keeps the amount of one of the two fixed. The first recipient's expected saving has to rise from $0$ to $d$ along
these moves, and a move that keeps a recipient's amount fixed changes that recipient's expected saving by at most
the variation. Counting the moves gives the bound: every allocation rule $\rho$ for a generating multiset of
compression $d$ satisfies
\begin{equation}\label{eq:lower}
  \eps(\rho) \;\ge\; \frac{d}{2n} \;=\; \frac{d}{2\,\ce{(B-r)/(r-2)}} .
\end{equation}

\para{The chain.} For $1 \le a \le B - 1$ let $A_a = (a, 0, \dots, 0, B - a)$, and for $1 \le s \le r - 2$ with
$a + s \le B - 1$ let
\[
  M_a^s \;=\; (a,\ \underbrace{1, \dots, 1}_{s},\ \underbrace{0, \dots, 0}_{r-2-s},\ B - a - s).
\]
All of these are demand vectors, and in each of them the $r - 2$ middle amounts are at most~1. Fix a generating
multiset of compression $d$ and an allocation rule $\rho$, put $\eps = \eps(\rho)$, and write $e(x) = \E_x S_1$.
By \ref{s:sum} and \ref{s:small},
\begin{equation}\label{eq:share}
  e(x) + \E_x S_r = d \qquad\text{for } x = A_a \text{ and } x = M_a^s .
\end{equation}
A \emph{step} from $a$ to $a + s$ consists of two comparisons.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item $A_a \sim_1 M_a^s$, both having first amount $a$. By~\ref{s:same}, $e(M_a^s) \le e(A_a) + \eps$.
\item $M_a^s \sim_r A_{a+s}$, both having last amount $B - a - s$. By~\ref{s:same} the expected saving of the last
  recipient differs by at most $\eps$ between them, and by~\eqref{eq:share} so does that of the first:
  $e(A_{a+s}) \le e(M_a^s) + \eps$.
\end{enumerate}
A step thus raises $e$ by at most $2\eps$. Two comparisons are free. If $a = 1$, the first recipient is owed~1
in both vectors of~(i), so $e(M_1^s) = e(A_1) = 0$. If $a + s = B - 1$, the last recipient is owed~1 in both
vectors of~(ii), so $e(A_{B-1}) = e(M_a^s) = d$ by~\eqref{eq:share}. Now go from $a = 1$ to $a = B - 1$ in steps of
at most $r - 2$. The least number of steps is $\ce{(B - 2)/(r - 2)} = n + 1$, which is at least two because
$B > r$, so the first and the last step are different steps and each has one free comparison. Summing,
\[
  d \;=\; e(A_{B-1}) - e(A_1) \;\le\; \bigl(2(n + 1) - 2\bigr)\,\eps \;=\; 2n\,\eps .
\]

\begin{figure*}[t]
\centering
\input{figures/rounding}
\caption{The construction for $r = 3$. (a)~Target intervals for $B = 7$ and $d = 2$: a recipient owed $v$ receives
an expected number of twos between $L(v)$ and $U(v)$. (b)~Cyclic-offset rounding. The targets of a demand vector
are laid end to end on $(0, d]$, and a recipient receives one two for each point of the grid $\{j - V\}$ in its
interval. Two offsets are shown, for the demand vectors $(2,2,3)$ and $(2,0,5)$. The first recipient's number of
twos differs between the two vectors exactly when a grid point falls in the hatched interval, which has length
$1/4$. (c)~The optimum $\eps^*(B, 3, d)$ for $4 \le B \le 13$ and every $d \ge 1$ for which a generating multiset
exists. White: twos and ones attain $d/(2(B-3))$ (Results~\ref{res:first} and~\ref{res:three}). Light grey:
$d/(2(B-3))$ is attained, and only by multisets with a part of size three (Section~\ref{sec:beyond}). Dark grey:
the optimum is $1/2$, above $d/(2(B-3))$ (Result~\ref{res:table}).}\label{fig:rounding}
\end{figure*}

\para{The example.} For $r = 3$ every step has $s = 1$, and for $B = 7$ the chain is
$(1,0,6)$, $(1,1,5)$, $(2,0,5)$, $(2,1,4)$, \dots, $(5,1,1)$, $(6,0,1)$: five steps and ten comparisons, of which
the first and the last are free (Figure~\ref{fig:chain}). For $\{2, 2, 1, 1, 1\}$ the bound reads $2 \le 8\eps$,
so $\eps \ge 1/4$. For $B = 4$ the chain is $(1,0,3)$, $(1,1,2)$, $(2,0,2)$, $(2,1,1)$, $(3,0,1)$, and each of
its two comparisons that cost is the comparison of the introduction: a recipient owed~2, once beside another
recipient owed~2 and once beside two recipients owed~1.

\para{What the argument uses.} It uses \ref{s:sum} to \ref{s:same} and nothing else about the multiset, so parts
of size three or more do not help against it. It compares the counts of two recipients only, on $2n$ pairs of
demand vectors. By~\eqref{eq:meanw} the same bound holds for $\eps_W$. And $\eps(\rho) = 0$ forces $d = 0$: the
expected part count is a function of the amount only when every part is a unit.

\section{Attaining the bound by cyclic-offset rounding}\label{sec:upper}

This section reads off from the chain what a rule that meets the bound has to do, and constructs from parts of
sizes two and one a rule that satisfies~\eqref{eq:upper} whenever $2d \le B - r$. When $r - 2$ divides $B - r$,
this rule attains the lower bound~\eqref{eq:lower}.

\para{What equality in the chain asks for.} Suppose a rule attains~\eqref{eq:lower} and $r - 2$ divides $B - r$.
Then all steps have size $r - 2$, every comparison of the chain that is not free is tight, and $e$ rises by
exactly $\eps = d(r-2)/(2(B-r))$ at each. Starting from $e(M_1^{r-2}) = 0$ and adding $2\eps$ per step, the
amounts $a$ that the chain visits have
\[
  e(M_a^{r-2}) = \frac{d\,(a - 1)}{B - r}, \qquad e(A_a) = \frac{d\,(a - r/2)}{B - r},
\]
the second for $1 < a < B - 1$, being the first less $\eps$; at the two ends $e(A_1) = 0$ and $e(A_{B-1}) = d$.
Both formulas are shares in proportion. In $M_a^{r-2}$ every recipient is owed at
least one, the amounts above one sum to $B - r$, and a recipient saves $d/(B-r)$ for each unit above one. In
$A_a$ with $1 < a < B - 1$ two recipients are owed at least $r - 1$ each, the amounts above $r/2$ sum to $B - r$,
and a recipient saves $d/(B - r)$ for each unit above $r/2$. A demand vector with some zero amounts lies between these two cases, and the chain
says nothing about amounts that it does not visit. The construction therefore extends both formulas to lines in
every amount $v$, cuts them off at $0$ and at $d$, and lets the expected saving of a recipient owed $v$ lie
anywhere between the two lines. Their vertical distance before they are cut off, $d(r-2)/(2(B-r))$, bounds the
variation that it concedes: if
$2d \le B - r$, there is an allocation rule $\rho$ for $d$ twos and $B - 2d$ ones with
\begin{equation}\label{eq:upper}
  \eps_W(\rho) \;\le\; \frac{d\,(r - 2)}{2\,(B - r)} .
\end{equation}
When $r - 2$ divides $B - r$, the right-hand side equals $d/(2n)$, and with~\eqref{eq:lower}
and~\eqref{eq:meanw} this gives $\eps^*(B, r, d) = \eps^*_W(B, r, d) = d(r-2)/(2(B-r))$.

\para{Why twos.} With $d$ twos and $B - 2d$ ones the saving of a recipient is its number of twos. An integer
vector $z = (z_1, \dots, z_r)$ is the vector of savings of an assignment that pays $x$ exactly when
\begin{equation}\label{eq:box}
  z_1 + \dots + z_r = d \quad\text{and}\quad 0 \le z_i \le \fl{x_i/2} \ \text{ for every } i ,
\end{equation}
because recipient $i$ then takes $x_i - 2z_i$ ones and these sum to $B - 2d$. An allocation rule is a law on the
integer points of~\eqref{eq:box} for every $x$, and the part count is $C_i = x_i - z_i$.

\para{Step 1: target intervals.} Write $\clip{u} = \min(1, \max(0, u))$ and define, for an amount $v \ge 0$,
\[
  U(v) = d\,\clip{\frac{v - 1}{B - r}}, \qquad L(v) = d\,\clip{\frac{v - r/2}{B - r}} .
\]
Clipping is monotone and does not increase distances, so $0 \le U(v) - L(v) \le d(r-2)/(2(B-r))$. We claim that
every demand vector $x$ has \emph{targets} $y = (y_1, \dots, y_r)$ with
\begin{enumerate}[label=(T\arabic*),leftmargin=2.4em]
\item\label{t:int} $L(x_i) \le y_i \le U(x_i)$ for every $i$,
\item\label{t:sum} $y_1 + \dots + y_r = d$,
\item\label{t:cap} $y_i \le \fl{x_i/2}$ for every $i$.
\end{enumerate}
\emph{The upper ends sum to at least $d$.} If some $x_i - 1 \ge B - r$ then $U(x_i) = d$. Otherwise no clipping
from above occurs, and the amounts above one sum to $B$ minus the number of positive amounts, which is at least
$B - r$. \emph{The lower ends sum to at most $d$.} If at most one lower end is positive, this holds because no end
exceeds $d$. If $h \ge 2$ amounts exceed $r/2$, their excesses sum to at most $B - h\,r/2 \le B - r$. \emph{Each upper end is within
capacity.} $U(0) = 0$, and for $v \ge 1$ we have $U(v) \le d(v-1)/(B-r) \le (v-1)/2 \le \fl{v/2}$ if
$v - 1 \le B - r$, and $U(v) = d \le (B-r)/2 \le (v-1)/2$ otherwise; this is where $2d \le B - r$ is used. Starting
from $y_i = L(x_i)$ and raising the coordinates in the order of the indices, each up to $U(x_i)$, until the sum
is $d$ gives targets $y(x)$ that satisfy \ref{t:int} to \ref{t:cap}.

In the example, $U(v) = (v-1)/2$ and $L(v) = (2v-3)/4$, clipped to $[0, 2]$:
\begin{center}
\small\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}l*{8}{c}@{}}
\toprule
$v$    & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 \\
\midrule
$L(v)$ & 0 & 0 & $1/4$ & $3/4$ & $5/4$ & $7/4$ & 2 & 2 \\
$U(v)$ & 0 & 0 & $1/2$ & 1 & $3/2$ & 2 & 2 & 2 \\
\bottomrule
\end{tabular}
\end{center}
The demand vector $(2, 2, 3)$ has upper ends $1/2 + 1/2 + 1 = 2$, so its targets are $(1/2, 1/2, 1)$. The demand
vector $(2, 0, 5)$ has lower ends $1/4 + 0 + 7/4 = 2$, so its targets are $(1/4, 0, 7/4)$. For three recipients
every demand vector is of one of these two kinds, and the targets are determined
(Figure~\ref{fig:rounding}(a)).

\para{Step 2: one uniform offset.} Targets are expectations, and \eqref{eq:box} asks for integers that sum to $d$
exactly. Systematic sampling~\cite{madow1949systematic} provides them. Let $Y_i = y_1 + \dots + y_i$ be the
partial sums, with $Y_0 = 0$ and $Y_r = d$, draw one number $V$ uniformly from $[0, 1)$, and give recipient $i$
\begin{equation}\label{eq:round}
  Z_i \;=\; \fl{Y_i + V} - \fl{Y_{i-1} + V}
\end{equation}
twos. In words: cut the segment $(0, d]$ into consecutive intervals of lengths $y_1, \dots, y_r$, lay over it the
grid of points $j - V$ for integers $j$, which has unit spacing and a uniformly random offset, and count the grid
points in each interval (Figure~\ref{fig:rounding}(b)). Four properties follow.
\begin{enumerate}[label=(R\arabic*),leftmargin=2.4em]
\item\label{r:sum} The sum telescopes: $Z_1 + \dots + Z_r = \fl{d + V} - \fl{V} = d$.
\item\label{r:cap} An interval of length $y_i$ contains $\fl{y_i}$ or $\ce{y_i}$ grid points. Hence
  $0 \le Z_i \le \ce{y_i} \le \fl{x_i/2}$ by~\ref{t:cap}, the capacity being an integer, and $Z$
  satisfies~\eqref{eq:box}.
\item\label{r:law} The offset of the grid against the left end of the $i$th interval is uniform, whatever the
  earlier targets are. So $Z_i$ is distributed as $\fl{y_i + V}$: it equals $\fl{y_i} + 1$ with probability
  $y_i - \fl{y_i}$ and $\fl{y_i}$ otherwise, and $\E Z_i = y_i$. We write $\tau(y_i)$ for this two-point law.
\item\label{r:w1} For $y \le y'$ we have $\fl{y + V} \le \fl{y' + V}$ for every $V$. This pair of random variables
  has laws $\tau(y)$ and $\tau(y')$ and expected distance $y' - y$, and no pair has less than the difference of
  the means. Hence $W_1(\tau(y), \tau(y')) = |y - y'|$.
\end{enumerate}
By \ref{r:sum} and \ref{r:cap} this is an allocation rule. By \ref{r:law} the part count of recipient $i$ at $x$
is $x_i$ minus a variable of law $\tau(y_i(x))$. By \ref{r:w1} and \ref{t:int}, two demand vectors $x \sim_i x'$
give laws of $C_i$ at distance $|y_i(x) - y_i(x')| \le U(x_i) - L(x_i)$, which proves~\eqref{eq:upper}. The targets
here are multiples of $1/D$ for $D = 2(B - r)$, and then $V$ may be drawn uniformly from the $D$ multiples of
$1/D$ in $[0, 1)$ without changing any of \ref{r:sum} to \ref{r:w1}: the rule needs one uniform integer below
$2(B - r)$ for each demand vector.

\para{The example, concluded.} At $(2, 2, 3)$ the partial sums are $1/2$, $1$ and $2$. For $V < 1/2$ the twos go to
the second and third recipients, and for $V \ge 1/2$ to the first and third: the first two assignments of
Section~\ref{sec:model}, with probability $1/2$ each, and the third with probability zero. At $(2, 0, 5)$ the partial sums are $1/4$, $1/4$ and $2$, and
the first recipient receives a two only for $V \ge 3/4$. A first recipient owed~2 thus counts one part with
probability $1/2$ at $(2, 2, 3)$ and with probability $1/4$ at $(2, 0, 5)$, and two parts otherwise. The laws are
at distance $1/4$, which is $U(2) - L(2)$ and the optimum for $B = 7$, $d = 2$. The rule of the introduction is
Step~2 for $B = 4$ and $d = 1$, where $2d \le B - r$ fails, with another choice of intervals: $[1/2, 1]$ at every
amount $v \ge 2$.

\section{Non-divisible budgets and higher compression}\label{sec:beyond}

The construction used the divisibility of $B - r$ by $r - 2$ only to meet the lower bound, and $2d \le B - r$ only
for the capacity~\ref{t:cap}. This section removes each hypothesis in turn and finds that neither removal is
free.

\begin{table*}[t]
\caption{Formal results, their Lean~4 declarations, and the form of the Lean statement. Every row is machine-checked,
for allocation rules and couplings with weights in an arbitrary ordered field \lean{F}. Axioms: P \texttt{propext};
C \texttt{Classical.choice}; Q \texttt{Quot.sound}. Declarations are in the namespace
\texttt{Coordination.Denominations.Minimax}, except \lean{criterion}, \lean{check\_iff} and \lean{sharp}, which are in
\texttt{Coordination.Denominations}.}\label{tab:status}
\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}r>{\RR}p{3.4cm}>{\RR}p{5.0cm}l>{\RR}X@{}}
\toprule
 & Result & Declarations & Axioms & The Lean statement \\
\midrule
\ref{res:lower} & Lower bound for every multiset and rule &
  \tl{Rule\.lower\_short}, \tl{Rule\.lower\_divisible}, \tl{Rule\.lower\_succ}, \tl{Rule\.zero\_iff} & \AxLower &
  For every \tl{p : Rule F ds r} with \tl{p\.Variation }$\eps$: $d/(2n) \le \eps$, with $n$ written in
  natural-number division \\
\addlinespace[2pt]
\ref{res:round} & Cyclic-offset rounding; two-point laws and their $W_1$ &
  \tl{sample\_spec}, \tl{cyclic\_mean}, \tl{cyclic\_wasserstein}, \tl{cyclic\_rule}, \tl{Rule\.coupling\_lower} &
  \AxRound &
  Targets are numerators over $D > 0$; the offset is $v/D$ for an integer $v$ from $0$ to $D - 1$; $W_1$ is the least
  cost over all couplings with weights in \tl{F} \\
\addlinespace[2pt]
\ref{res:first} & First family: optimum $d(r-2)/(2(B-r))$ &
  \tl{linearTargets}, \tl{linear\_rule}, \tl{optimum\_divisible} & \AxFirst &
  \tl{Optimum F B r d v}: both optima equal $v$. Divisibility is stated as $r - 2 \mid B - 2$, which is the same
  condition because $(B - 2) - (B - r) = r - 2$ \\
\addlinespace[2pt]
\ref{res:second} & Second family: optimum $d(r-2)/(2(B-r+1))$ &
  \tl{parityTargets}, \tl{parity\_rule}, \tl{optimum\_even}, \tl{optimum\_four\_recipients} & \AxSecond &
  As for Result~\ref{res:first}; parity of $B$ follows from the divisibility \\
\addlinespace[2pt]
\ref{res:nine} & $r = 5$: optimum $2d/7$ for $B = 9$ and $2/3$ for $B = 6$ &
  \tl{Rule\.lower\_nine}, \tl{optimum\_nine}, \tl{Rule\.lower\_six}, \tl{optimum\_six} & \AxNine &
  \tl{Optimum F 9 5 d (4d/14)} for $d \le 2$; \tl{Optimum F 6 5 1 (2/3)} \\
\addlinespace[2pt]
\ref{res:three} & Twos and ones at their limit; size three; $B = 4$ &
  \tl{Rule\.twos\_boundary}, \tl{optimum\_ten}, \tl{optimum\_four\_units}, \tl{Rule\.three\_needed},
  \tl{ten\_unique} & \AxThree &
  (a)~$1/2 \le \eps$ for every rule on \tl{parts B d} with $2d = B - r + 1$; (b)~\tl{Optimum F 10 3 4 (2/7)};
  (c)~\tl{Optimum F 4 3 1 (1/2)}; (d)~a list of six parts has a rule of variation $2/7$ if and only if it is a
  permutation of \tl{[3,2,2,1,1,1]} \\
\addlinespace[2pt]
\ref{res:table} & The 75 optima of Table~\ref{tab:lp} &
  \tl{table\_optimum}, \tl{table\_size}, \tl{table\_end}, \tl{three\_needed\_four} & \AxTable &
  \tl{MeanOptimum F B r d v} for every entry, from a certificate that the kernel evaluates; no multiset is
  generating past the end of a row \\
\addlinespace[2pt]
 & Generating multisets, \eqref{eq:criterion} (known~\cite{pattshamir2000exact}) &
  \tl{criterion}, \tl{check\_iff}, \tl{sharp}, \tl{units\_needed}, \tl{twos\_universal} & \AxKnown &
  Stated for \tl{n} payments, which is $r - 1$ here; the multiset is a list, sorted by the checker \\
\bottomrule
\end{tabularx}
\end{table*}

\para{A second family: even $r$.} If $r - 2$ does not divide $B - r$ and $d \ge 1$, the bounds \eqref{eq:lower}
and \eqref{eq:upper} differ; for $r = 4$, $B = 7$ and $d = 1$ they are $1/4$ and $1/3$. For even $r$ and odd $B$ the
lower one is right when $r - 2$ divides $B - r + 1$ and $2d \le B - r + 1$. The intervals change. Let $c(v) = \fl{v/2}$ be the capacity
of an amount and $H = (B - r + 1)/2$, an integer. Among $r$ amounts with an odd sum the number of odd ones is odd,
hence between $1$ and $r - 1$, and therefore
\[
  H \;\le\; c(x_1) + \dots + c(x_r) \;\le\; H + \frac{r - 2}{2} .
\]
The total capacity is at least $H$ and exceeds it by at most $(r-2)/2$. Accordingly put
\[
  U(v) = d\,\clip{\frac{c(v)}{H}}, \qquad L(v) = d\,\clip{\frac{c(v) - (r-2)/4}{H}} .
\]
For $d \le H$, that is $2d \le B - r + 1$, the three checks of Step~1 go through in the same way: the upper ends
sum to at least $d$ because the capacities sum to at least $H$; two or more positive lower ends sum to at most
$d\,(H + (r-2)/2 - 2(r-2)/4)/H = d$; and $U(v) \le d\,c(v)/H \le c(v)$. Step~2 is unchanged, with $D = 4H$. The
resulting rule on $d$ twos and $B - 2d$ ones has
\begin{equation}\label{eq:upper2}
  \eps_W(\rho) \;\le\; \frac{d\,(r-2)}{4H} \;=\; \frac{d\,(r-2)}{2\,(B - r + 1)} ,
\end{equation}
and when $r - 2$ divides $B - r + 1$ this is $d/(2n)$. For four recipients and every odd $B \ge 5$ the optimum is
therefore $d/(B - 3)$ for all $d$ with $2d \le B - 3$; at $B = 7$, $d = 1$ it is $1/4$.

\para{The chain bound is not always attained.} For $r = 5$ and $B = 9$ the bound~\eqref{eq:lower} is $d/4$, and
the optimum is $2d/7$. The chain lets two recipients share the compression; here three do. Let $\rho$ be a rule
with variation $\eps$ in mean, and write $s_i(x) = \E_x S_i$ for the expected saving of recipient $i$ at $x$; the
inequalities that follow are between these expectations and need not hold for the savings of a single
assignment. At $(1, 1, 5, 1, 1)$ only the third recipient is owed more than one, so $s_3 = d$. At
$(4, 0, 5, 0, 0)$ the third is owed~5 again, so $s_3 \ge d - \eps$ and $s_1 = d - s_3 \le \eps$. At
$(4, 2, 1, 1, 1)$ the first is owed~4 again, so $s_1 \le 2\eps$ and $s_2 = d - s_1 \ge d - 2\eps$. At
$(2, 2, 5, 0, 0)$ the second is owed~2 again, so $s_2 \ge d - 3\eps$; also $s_1 \ge d - 3\eps$ by the same argument
with the first two recipients exchanged, and $s_3 \ge d - \eps$. The three expected savings sum to $d$, so
$d \ge 3d - 7\eps$ and $\eps \ge 2d/7$.

The construction of Section~\ref{sec:upper} attains this bound with the intervals
$[\,d\,v/14,\ d\,(v+4)/14\,]$ for $v = 2, 3, 4$, $[\,5d/7,\ d\,]$ for $v \ge 5$ and $\{0\}$ for $v \le 1$, of
width at most $2d/7$, for $d = 1$ and $d = 2$, which are all the positive compressions that $B = 9$ admits for five
recipients. The checks of Step~1 are these. If some amount is at least~5, its upper end is $d$, its lower end is $5d/7$, and
the other amounts sum to at most~4, so their lower ends sum to at most $4d/14$. Otherwise the lower ends sum to at
most $9d/14$; and $h \ge 2$ amounts are at least~2, these sum to at least $4 + h$, and their upper ends sum to at
least $d\,(4 + 5h)/14 \ge d$. The upper ends $6d/14$, $7d/14$ and $8d/14$ at $v = 2, 3, 4$ are within the
capacities $1$, $1$ and $2$ because $d \le 2$.

The same effect appears for $r = 5$ and $B = 6$, where $\{2, 1, 1, 1, 1\}$ is the only multiset of five parts and
\eqref{eq:lower} gives $1/2$. At $(2, 2, 2, 0, 0)$ its single two goes to one of three recipients, so one of them
receives it with probability at most $1/3$; at the demand vector in which that recipient is owed~2 and the others
are owed~1, it receives the two with certainty. The variation is therefore at least $2/3$. The rule that gives the
two to one of the recipients owed at least~2, chosen uniformly, attains $2/3$: at most three recipients are owed
at least~2, so a recipient owed at least~2 receives the two with probability $1$, $1/2$ or $1/3$, and two laws of
a count that takes two adjacent values are at 1-Wasserstein distance the difference of these probabilities. Hence
$\eps^*(6, 5, 1) = \eps^*_W(6, 5, 1) = 2/3$.

\para{Twos and ones at their limit.} By Section~\ref{sec:model}, twos and ones are generating up to
$2d \le B - r + 1$, one step beyond $2d \le B - r$ when $B - r$ is odd. At that step, $2d = B - r + 1$, every
allocation rule for them has $\eps(\rho) \ge 1/2$. Choose even $v, w \ge 2$ with $v + w = B - r + 3$ and the
demand vector $(v, w, 0, 1, \dots, 1)$. Its capacities sum to $(v + w)/2 = d + 1$, so by~\eqref{eq:box} exactly one
unit of capacity stays unused, and it is the first or the second recipient's: for one of the two, the expected
saving is at least $1/2$ below its capacity. If it is the first, compare with $(v, 1, \dots, 1, B - r + 2 - v)$:
the last amount is odd, the capacities sum to $d$, and every recipient saves its full capacity, the first $v/2$.
The two vectors agree in the first amount. If it is the second, compare in the same way with
$(v - 1, w, 1, \dots, 1)$, where the first amount is odd and the second recipient saves $w/2$. For $r = 3$ and $B = 4$ these are the vectors $(2, 2, 0)$ and $(2, 1, 1)$ of the
introduction.

\para{A part of size three does better.} For $r = 3$ the lower bound at the same step is
$d/(2(B-3)) = (B-2)/(4(B-3))$, which is below $1/2$ for $B > 4$. For $B = 10$ and $d = 4$ it is $2/7$, and
$\{3, 2, 2, 1, 1, 1\}$ attains it. The targets are those of Section~\ref{sec:upper} continued past the capacity
of twos: a recipient owed $v$ has expected saving $4\clip{(v-1)/7}$ if every amount is positive and
$4\clip{(v-3/2)/7}$ if some amount is zero. A recipient owed~3 then saves $8/7$ on average beside two positive amounts,
which twos cannot give, since at most one two fits into three, and a part of size three can, since it saves two.
Appendix~\ref{app:lp} lists, for each demand vector, seven assignments that realize these expectations with
two-point laws when one of them is drawn uniformly, so that $\eps^*(10, 3, 4) = \eps^*_W(10, 3, 4) = 2/7$.

\para{A part of size three is necessary.} Let $r = 3$ and $B \ge 5$, and let $\rho$ be a rule for a generating
multiset of compression $d$ with $\eps(\rho) = d/(2(B-3))$. Every step of the chain of Section~\ref{sec:lower} has
size one and every comparison that is not free is tight, so, as in Section~\ref{sec:upper},
$\E_x S_1 = d(a-1)/(B-3)$ at $x = (a, 1, B - a - 1)$ for $1 \le a \le B - 2$. A recipient owed~3 saves two if it
receives a part of size three and at most one otherwise, and a recipient owed~2 saves one if it receives a part
of size two and nothing otherwise. If $2d > B - 3$, the expected saving at $(3, 1, B - 4)$ exceeds one, so the
multiset has a part of size three. For $B = 10$ and $d = 4$ the expected saving is $8/7$ at $(3, 1, 6)$ and $4/7$
at $(2, 1, 7)$, so the multiset has a part of size three and a part of size two. These two parts save three of
the four units of compression, and the fourth requires one more part of size two. Hence
$\{3, 2, 2, 1, 1, 1\}$ is the only multiset of six parts with a rule of variation $2/7$; in particular neither
$\{4, 2, 1, 1, 1, 1\}$ nor $\{3, 3, 1, 1, 1, 1\}$ has one.

\para{Three recipients, all compressions.} Figure~\ref{fig:rounding}(c) shows the optimum for $r = 3$ and
$B \le 13$ at every compression. Up to $2d \le B - 3$ it is $d/(2(B-3))$ with twos and ones. One step further it
is still $d/(2(B-3))$ for $B = 10$, $12$ and $13$, each time only with a part of size three by the preceding
paragraph, and it is $1/2$ for
$B = 6$, $7$, $8$, $9$ and $11$; for $B = 4$ the two values coincide. At every larger compression, down to the fewest parts that are generating, it is
exactly $1/2$. We do not have a closed form that covers these cases.

\section{Formal results}\label{sec:proved}

Table~\ref{tab:status} lists the results. Lean~4 checks all of them, without Mathlib and without \texttt{sorry}, in
the modules \texttt{Coordination.Denominations*}; the axioms of each are named in the table and are among the three of
Lean's standard library (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The probabilities of
allocation rules and the weights of couplings lie in an arbitrary ordered field, so the results hold for all real
probability laws and couplings, and no less for rational ones. The rules that attain the optima have rational
probabilities in every case. Appendix~\ref{app:statements} reproduces the Lean statements, printed from the compiled
modules. The last column of the table and the list at the end of this section state how they differ in form from those
given here.

\begin{res}[lower bound]\label{res:lower}
Let $r \ge 3$ and $B > r$, let $P$ be a multiset of $m$ positive integers with sum $B$, and let $\rho$ be an
allocation rule for $P$. Then \mbox{$\eps(\rho) \ge (B - m) / (2\ce{(B-r)/(r-2)})$}, and $\eps_W(\rho)$ satisfies
the same bound. In particular $\eps(\rho) = 0$ if and only if every part is one.
\rpart{Assumes.} Nothing beyond the model of Section~\ref{sec:model}. The laws $\rho_x$ are arbitrary.
\rpart{Does not cover.} Whether the bound is attained, which is Results~\ref{res:first} to~\ref{res:table}. A
payer that may leave some demand vector unpaid, or pay it inexactly.
\end{res}

\begin{res}[cyclic-offset rounding]\label{res:round}
Let $D$ be a positive integer and $2d \le B$, and for every demand vector $x$ let $y(x)$ be non-negative
multiples of $1/D$ that satisfy \ref{t:sum} and \ref{t:cap}. For every offset $V \in \{0, 1/D, \dots, (D-1)/D\}$, giving recipient $i$ the number $Z_i$ of
twos in~\eqref{eq:round} and $x_i - 2Z_i$ ones is an assignment of $d$ twos and $B - 2d$ ones that pays $x$. Under
a uniform offset, $x_i - C_i$ has the law $\tau(y_i(x))$, with mean $y_i(x)$. For $x \sim_i x'$ the laws of $C_i$
are at 1-Wasserstein distance $|y_i(x) - y_i(x')|$, which is also the absolute difference of their means.
\rpart{Assumes.} Targets with a common denominator, which the constructions of this paper have.
\rpart{Does not cover.} The joint law of the counts of several recipients: the $Z_i$ need not be independent,
and two recipients who compare their counts are outside the model.
\end{res}

\begin{res}[first family]\label{res:first}
Let $r \ge 3$, $B > r$ and $2d \le B - r$. Targets that satisfy \ref{t:int} to \ref{t:cap} exist for every demand
vector, and the rule of Result~\ref{res:round} for them has $\eps_W(\rho) \le d(r-2)/(2(B-r))$. If moreover
$r - 2$ divides $B - r$, then $\eps^*(B, r, d) = \eps^*_W(B, r, d) = d(r-2)/(2(B-r))$.
\rpart{Assumes.} Nothing further.
\rpart{Does not cover.} The optimum when $r - 2$ does not divide $B - r$, where the upper bound stands and may
not be sharp, or when $2d > B - r$.
\end{res}

\begin{res}[second family]\label{res:second}
Let $r \ge 4$ be even, $B > r$ odd and $2d \le B - r + 1$. The rule of Result~\ref{res:round} for the intervals of
Section~\ref{sec:beyond} has $\eps_W(\rho) \le d(r-2)/(2(B-r+1))$. If moreover $r - 2$ divides $B - r + 1$, then
$\eps^*(B, r, d) = \eps^*_W(B, r, d) = d(r-2)/(2(B-r+1))$. For $r = 4$ and every odd $B \ge 5$ this is
$d/(B-3)$.
\rpart{Assumes.} Nothing further.
\rpart{Does not cover.} The optimum when $r - 2$ does not divide $B - r + 1$, where under the hypotheses above the
upper bound of this result still stands and may not be sharp, or when $r$ is odd, $B$ is even or $2d > B - r + 1$.
\end{res}

\begin{res}[two cases above the chain bound]\label{res:nine}
For $r = 5$, $B = 9$ and $d \in \{1, 2\}$: $\eps^*(9, 5, d) = \eps^*_W(9, 5, d) = 2d/7$, while
Result~\ref{res:lower} gives $d/4$. For $r = 5$, $B = 6$ and $d = 1$: $\eps^*(6, 5, 1) = \eps^*_W(6, 5, 1) = 2/3$,
while Result~\ref{res:lower} gives $1/2$.
\rpart{Assumes.} Nothing further.
\rpart{Does not cover.} Any other pair $(r, B)$.
\end{res}

\begin{res}[twos and ones at their limit; a part of size three]\label{res:three}
(a)~Let $r \ge 3$, $B > r$ and $2d = B - r + 1$. Every allocation rule for $d$ twos and $B - 2d$ ones has
$\eps(\rho) \ge 1/2$. (b)~For $r = 3$, $B = 10$ and $d = 4$: $\eps^*(10, 3, 4) = \eps^*_W(10, 3, 4) = 2/7$, attained
by a rule for $\{3, 2, 2, 1, 1, 1\}$ with seven equally likely assignments for each demand vector, while every rule
for $\{2, 2, 2, 2, 1, 1\}$ has $\eps(\rho) \ge 1/2$. (c)~For $r = 3$ and $B = 4$: $\eps^*(4, 3, 1) =
\eps^*_W(4, 3, 1) = 1/2$. (d)~For $r = 3$, $B = 10$ and $d = 4$, no multiset of six parts other than
$\{3, 2, 2, 1, 1, 1\}$ has an allocation rule with $\eps(\rho) = 2/7$. For $r = 3$, $B \ge 5$ and $2d > B - 3$,
every multiset that has a rule with $\eps(\rho) = d/(2(B-3))$ has a part of size three.
\rpart{Assumes.} Nothing further.
\rpart{Does not cover.} Whether twos and ones attain $1/2$ in~(a): they do in~(c), and for
$r = 5$, $B = 6$ their least variation is $2/3$.
\end{res}

\begin{res}[the table of optima]\label{res:table}
Every entry of Table~\ref{tab:lp} is the value $\eps^*(B, r, d)$ for its $B$, $r$ and $d$, and at every compression past
the end of a row no multiset is generating. For $r = 4$ and $(B, d) = (10, 4)$ or $(12, 5)$ every generating multiset has
a part of size three.
\rpart{Assumes.} Nothing further.
\rpart{Does not cover.} $\eps^*_W$ for the entries outside Results~\ref{res:first} to~\ref{res:three}: the rules behind
those entries attain the optimum in mean, and their variation in 1-Wasserstein distance is not bounded here.
\end{res}

\para{What binds the Lean statements to these.}
\begin{itemize}
\item \emph{Multisets and assignments.} A multiset is a list of parts and an assignment is the list of the
  recipients of the parts, in the same order; \lean{Route ds x i} says that the assignment \lean{i} of the parts
  \lean{ds} pays \lean{x}. The lower bounds are for every list, hence for every order of the parts; the
  constructions fix one order.
\item \emph{Probabilities.} For fixed parts and $r$ the assignments form a finite set, so a probability law on them is a
  non-negative weight function with sum one. The weights lie in a type \lean{F} with the axioms of a totally ordered
  field (\lean{OrderedField F}); the instance for the rational numbers is proved. The real numbers satisfy the same
  axioms. Lean's core library does not contain them, and that instance is not constructed.
\item \emph{Rules.} \lean{Rule F ds r} gives for every demand vector a weight for every assignment, with sum one,
  non-negative, and zero for an assignment that does not pay. The rules that the constructions produce are lists of $D$
  equally likely assignments, repetitions allowed (\lean{Law ds r D}), and \lean{Law.rule} turns such a list into a
  \lean{Rule F ds r} for every \lean{F}.
\item \emph{Variation in mean.} \lean{p.Variation }$\eps$ states $\E_x C_i \le \E_{x'} C_i + \eps$ for all
  $x \sim_i x'$, that is $\eps(\rho) \le \eps$.
\item \emph{1-Wasserstein distance.} A part count is at most the number $m$ of parts. A coupling of two laws on
  $\{0, \dots, m\}$ is a non-negative function on pairs with these marginals (\lean{Joint}), and
  \lean{Wasserstein m }$\mu$~$\nu$~\lean{t} says that one coupling has expected distance \lean{t} and none, whatever its
  weights in \lean{F}, has less. The coupling of~\ref{r:w1} applies one offset to the two marginal laws $\tau(y_i(x))$ and $\tau(y_i(x'))$. It is not the pair of
  counts that the rule produces from one draw of $V$ at $x$ and at $x'$: there the offset reaches recipient $i$
  shifted by the earlier targets, which differ between the two demand vectors, and the two counts can differ
  although their laws are equal. Lean reorders the $D$ outcomes of each marginal before it couples them
  (\lean{roundVec\_perm}, \lean{cyclic\_wasserstein}).
\item \emph{Optimum.} \lean{Optimum F B r d v} says that every rule for every list of $B - d$ positive parts with sum
  $B$ has variation in mean at least \lean{v}, and that one rule for one such list has variation at most \lean{v} in
  1-Wasserstein distance. \lean{MeanOptimum} has the variation in mean in both places. Lists that are not generating
  have no rule and need no exclusion.
\end{itemize}

\section{Related work}\label{sec:related}

\input{related}

\section{Conclusion}\label{sec:conclusion}

Cutting a budget into fewer parts than units makes a recipient's part count depend on what the others are owed,
and randomization bounds the dependence without removing it. For $B - d$ parts the expected count has to vary by
at least \mbox{$d / (2\ce{(B-r)/(r-2)})$}, and in two families of parameters twos and ones with one random offset achieve
exactly this, for the whole law of the count in 1-Wasserstein distance. Three questions remain open. The first is
the optimum for the remaining pairs $(r, B)$ at low compression, where the case $r = 5$, $B = 9$ shows that more
than two recipients have to be played against each other. The second is the optimum beyond the reach of twos and
ones: for three recipients it is $d/(2(B-3))$ at some compressions and $1/2$ at all others up to $B = 13$, and
for $B > 13$ we know neither which compressions are of the first kind nor whether $1/2$ is the largest value. The
third is a richer observation: the model gives each recipient its own count, and two recipients who pool what
they see observe a pair of counts whose joint law the construction does not control.

{\bibliographystyle{abbrvunsrt}
\bibliography{refs}}

\appendix
\input{appendix}

\end{document}

%% file: figures/preamble.tex
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing,patterns}
\tikzset{
  >={Stealth[length=1.7mm,width=1.3mm]},
  every picture/.style={line width=0.5pt,font=\footnotesize},
  lbl/.style={font=\scriptsize,inner sep=1pt},
  bx/.style={draw,align=center,inner sep=2.5pt,font=\scriptsize},
  pt/.style={circle,fill=black,inner sep=1.25pt},
  opt/.style={circle,draw,fill=white,inner sep=1.15pt},
}

%% file: allocation-theorems.tex
\newcommand{\LeanRoute}{\begin{leanbox}
inductive\ Coordination.\allowbreak{}Denominations.\allowbreak{}Route\ :\\
\ \ List\ Nat\ \ensuremath{\to}\ List\ Nat\ \ensuremath{\to}\ List\ Nat\ \ensuremath{\to}\ Prop\\
constructor\ Coordination.\allowbreak{}Denominations.\allowbreak{}Route.\allowbreak{}done\ (r\ :\ List\ Nat)\\
\ \ (h\ :\ r.\allowbreak{}sum\ =\ 0)\ :\ Route\ []\ r\ []\\
constructor\ Coordination.\allowbreak{}Denominations.\allowbreak{}Route.\allowbreak{}give\ (d\ :\ Nat)\ (a\ :\ List\ Nat)\\
\ \ (x\ :\ Nat)\ (b\ :\ List\ Nat)\ \{ds\ i\ :\ List\ Nat\}\\
\ \ (rest\ :\ Route\ ds\ (a\ ++\ x\ ::\ b)\ i)\ :\\
\ \ Route\ (d\ ::\ ds)\ (a\ ++\ (d\ +\ x)\ ::\ b)\ (a.\allowbreak{}length\ ::\ i)
\end{leanbox}}
\newcommand{\LeanPositive}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Counts.\allowbreak{}positive\ (ds\ :\ List\ Nat)\ :\\
\ \ Prop\ :=\\
\ \ \ensuremath{\forall}\ (d\ :\ Nat),\ d\ \ensuremath{\in}\ ds\ \ensuremath{\to}\ 0\ \ensuremath{<}\ d
\end{leanbox}}
\newcommand{\LeanOrderedField}{\begin{leanbox}
class\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}OrderedField.\allowbreak{}\{u\}\\
\ \ (F\ :\ Type\ u)\ :\ Type\ u\\
\ \ zero\ :\ F\\
\ \ one\ :\ F\\
\ \ add\_\allowbreak{}assoc\ :\ \ensuremath{\forall}\ (a\ b\ c\ :\ F),\ a\ +\ b\ +\ c\ =\ a\ +\ (b\ +\ c)\\
\ \ add\_\allowbreak{}comm\ :\ \ensuremath{\forall}\ (a\ b\ :\ F),\ a\ +\ b\ =\ b\ +\ a\\
\ \ add\_\allowbreak{}zero\ :\ \ensuremath{\forall}\ (a\ :\ F),\ a\ +\ OrderedField.\allowbreak{}zero\ =\ a\\
\ \ add\_\allowbreak{}neg\ :\ \ensuremath{\forall}\ (a\ :\ F),\ a\ +\ {-}a\ =\ OrderedField.\allowbreak{}zero\\
\ \ mul\_\allowbreak{}assoc\ :\ \ensuremath{\forall}\ (a\ b\ c\ :\ F),\ a\ *\ b\ *\ c\ =\ a\ *\ (b\ *\ c)\\
\ \ mul\_\allowbreak{}comm\ :\ \ensuremath{\forall}\ (a\ b\ :\ F),\ a\ *\ b\ =\ b\ *\ a\\
\ \ mul\_\allowbreak{}one\ :\ \ensuremath{\forall}\ (a\ :\ F),\ a\ *\ OrderedField.\allowbreak{}one\ =\ a\\
\ \ mul\_\allowbreak{}add\ :\ \ensuremath{\forall}\ (a\ b\ c\ :\ F),\ a\ *\ (b\ +\ c)\ =\ a\ *\ b\ +\ a\ *\ c\\
\ \ zero\_\allowbreak{}ne\_\allowbreak{}one\ :\ OrderedField.\allowbreak{}zero\ \ensuremath{\ne}\ OrderedField.\allowbreak{}one\\
\ \ mul\_\allowbreak{}inv\ :\\
\ \ \ \ \ensuremath{\forall}\ (a\ :\ F),\\
\ \ \ \ \ \ a\ \ensuremath{\ne}\ OrderedField.\allowbreak{}zero\ \ensuremath{\to}\ a\ *\ a\ensuremath{{}^{-}}\ensuremath{{}^{1}}\ =\ OrderedField.\allowbreak{}one\\
\ \ inv\_\allowbreak{}zero\ :\ OrderedField.\allowbreak{}zero\ensuremath{{}^{-}}\ensuremath{{}^{1}}\ =\ OrderedField.\allowbreak{}zero\\
\ \ le\_\allowbreak{}trans\ :\ \ensuremath{\forall}\ (a\ b\ c\ :\ F),\ a\ \ensuremath{\le}\ b\ \ensuremath{\to}\ b\ \ensuremath{\le}\ c\ \ensuremath{\to}\ a\ \ensuremath{\le}\ c\\
\ \ le\_\allowbreak{}antisymm\ :\ \ensuremath{\forall}\ (a\ b\ :\ F),\ a\ \ensuremath{\le}\ b\ \ensuremath{\to}\ b\ \ensuremath{\le}\ a\ \ensuremath{\to}\ a\ =\ b\\
\ \ le\_\allowbreak{}total\ :\ \ensuremath{\forall}\ (a\ b\ :\ F),\ a\ \ensuremath{\le}\ b\ \ensuremath{\lor}\ b\ \ensuremath{\le}\ a\\
\ \ add\_\allowbreak{}le\_\allowbreak{}add\ :\ \ensuremath{\forall}\ (a\ b\ c\ :\ F),\ a\ \ensuremath{\le}\ b\ \ensuremath{\to}\ a\ +\ c\ \ensuremath{\le}\ b\ +\ c\\
\ \ mul\_\allowbreak{}nonneg\ :\\
\ \ \ \ \ensuremath{\forall}\ (a\ b\ :\ F),\\
\ \ \ \ \ \ OrderedField.\allowbreak{}zero\ \ensuremath{\le}\ a\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ OrderedField.\allowbreak{}zero\ \ensuremath{\le}\ b\ \ensuremath{\to}\ OrderedField.\allowbreak{}zero\ \ensuremath{\le}\ a\ *\ b
\end{leanbox}}
\newcommand{\LeanRatField}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}instOrderedFieldRat\ :\\
\ \ OrderedField\ Rat
\end{leanbox}}
\newcommand{\LeanSum}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}sum.\allowbreak{}eq\_\allowbreak{}foldr.\allowbreak{}\{u,\ v\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{\ensuremath{\alpha}\ :\ Type\ v\}\ (l\ :\ List\ \ensuremath{\alpha})\\
\ \ (f\ :\ \ensuremath{\alpha}\ \ensuremath{\to}\ F)\ :\ sum\ l\ f\ =\ List.\allowbreak{}foldr\ (fun\ a\ s\ \ensuremath{\mapsto}\ f\ a\ +\ s)\ 0\ l
\end{leanbox}}
\newcommand{\LeanWords}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}words\ (r\ :\ Nat)\ :\\
\ \ Nat\ \ensuremath{\to}\ List\ (List\ Nat)
\end{leanbox}}
\newcommand{\LeanMemWords}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}mem\_\allowbreak{}words\ \{r\ m\ :\ Nat\}\\
\ \ \{i\ :\ List\ Nat\}\ :\\
\ \ i\ \ensuremath{\in}\ words\ r\ m\ \ensuremath{\leftrightarrow}\ i.\allowbreak{}length\ =\ m\ \ensuremath{\land}\ \ensuremath{\forall}\ (j\ :\ Nat),\ j\ \ensuremath{\in}\ i\ \ensuremath{\to}\ j\ \ensuremath{<}\ r
\end{leanbox}}
\newcommand{\LeanRule}{\begin{leanbox}
structure\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}\{u\}\ (F\ :\ Type\ u)\\
\ \ [OrderedField\ F]\ (ds\ :\ List\ Nat)\ (r\ :\ Nat)\ :\ Type\ u\\
\ \ weight\ :\ List\ Nat\ \ensuremath{\to}\ List\ Nat\ \ensuremath{\to}\ F\\
\ \ nonneg\ :\\
\ \ \ \ \ensuremath{\forall}\ (x\ :\ List\ Nat),\\
\ \ \ \ \ \ x.\allowbreak{}length\ =\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ x.\allowbreak{}sum\ =\ ds.\allowbreak{}sum\ \ensuremath{\to}\ \ensuremath{\forall}\ (i\ :\ List\ Nat),\ 0\ \ensuremath{\le}\ self.\allowbreak{}weight\ x\ i\\
\ \ total\ :\\
\ \ \ \ \ensuremath{\forall}\ (x\ :\ List\ Nat),\\
\ \ \ \ \ \ x.\allowbreak{}length\ =\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ x.\allowbreak{}sum\ =\ ds.\allowbreak{}sum\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ sum\ (words\ r\ ds.\allowbreak{}length)\ (self.\allowbreak{}weight\ x)\ =\ 1\\
\ \ support\ :\\
\ \ \ \ \ensuremath{\forall}\ (x\ :\ List\ Nat),\\
\ \ \ \ \ \ x.\allowbreak{}length\ =\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ x.\allowbreak{}sum\ =\ ds.\allowbreak{}sum\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ensuremath{\forall}\ (i\ :\ List\ Nat),\ self.\allowbreak{}weight\ x\ i\ \ensuremath{\ne}\ 0\ \ensuremath{\to}\ Route\ ds\ x\ i
\end{leanbox}}
\newcommand{\LeanExpect}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}expect.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ :\ Nat\}\\
\ \ (p\ :\ Rule\ F\ ds\ r)\ (x\ :\ List\ Nat)\ (f\ :\ List\ Nat\ \ensuremath{\to}\ F)\ :\ F\ :=\\
\ \ sum\ (words\ r\ ds.\allowbreak{}length)\ fun\ i\ \ensuremath{\mapsto}\ p.\allowbreak{}weight\ x\ i\ *\ f\ i
\end{leanbox}}
\newcommand{\LeanMean}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}mean.\allowbreak{}\{u\}\ \{F\ :\ Type\ u\}\\
\ \ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ :\ Nat\}\ (p\ :\ Rule\ F\ ds\ r)\\
\ \ (x\ :\ List\ Nat)\ (j\ :\ Nat)\ :\ F\ :=\\
\ \ p.\allowbreak{}expect\ x\ fun\ i\ \ensuremath{\mapsto}\ \ensuremath{\uparrow}(List.\allowbreak{}count\ j\ i)
\end{leanbox}}
\newcommand{\LeanVariation}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}Variation.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ :\ Nat\}\\
\ \ (p\ :\ Rule\ F\ ds\ r)\ (\ensuremath{\varepsilon}\ :\ F)\ :\ Prop\ :=\\
\ \ \ensuremath{\forall}\ (x\ y\ :\ List\ Nat),\\
\ \ \ \ x.\allowbreak{}length\ =\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ x.\allowbreak{}sum\ =\ ds.\allowbreak{}sum\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ y.\allowbreak{}length\ =\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ y.\allowbreak{}sum\ =\ ds.\allowbreak{}sum\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ensuremath{\forall}\ (j\ :\ Nat),\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ j\ \ensuremath{<}\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ x[j]?.\allowbreak{}getD\ 0\ =\ y[j]?.\allowbreak{}getD\ 0\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ p.\allowbreak{}mean\ x\ j\ \ensuremath{\le}\ p.\allowbreak{}mean\ y\ j\ +\ \ensuremath{\varepsilon}
\end{leanbox}}
\newcommand{\LeanLawOfCount}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}law.\allowbreak{}\{u\}\ \{F\ :\ Type\ u\}\\
\ \ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ :\ Nat\}\ (p\ :\ Rule\ F\ ds\ r)\\
\ \ (x\ :\ List\ Nat)\ (j\ c\ :\ Nat)\ :\ F\ :=\\
\ \ sum\ (words\ r\ ds.\allowbreak{}length)\ fun\ i\ \ensuremath{\mapsto}\\
\ \ \ \ if\ List.\allowbreak{}count\ j\ i\ =\ c\ then\ p.\allowbreak{}weight\ x\ i\ else\ 0
\end{leanbox}}
\newcommand{\LeanGap}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}gap\ (a\ b\ :\ Nat)\ :\ Nat\ :=\\
\ \ a\ {-}\ b\ +\ (b\ {-}\ a)
\end{leanbox}}
\newcommand{\LeanJoint}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Joint.\allowbreak{}\{u\}\ \{F\ :\ Type\ u\}\\
\ \ [OrderedField\ F]\ (m\ :\ Nat)\ (\ensuremath{\mu}\ \ensuremath{\nu}\ :\ Nat\ \ensuremath{\to}\ F)\\
\ \ (\ensuremath{\pi}\ :\ Nat\ \ensuremath{\to}\ Nat\ \ensuremath{\to}\ F)\ :\ Prop\ :=\\
\ \ (\ensuremath{\forall}\ (a\ b\ :\ Nat),\ 0\ \ensuremath{\le}\ \ensuremath{\pi}\ a\ b)\ \ensuremath{\land}\\
\ \ \ \ (\ensuremath{\forall}\ (a\ :\ Nat),\\
\ \ \ \ \ \ \ \ a\ \ensuremath{\le}\ m\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ (sum\ (List.\allowbreak{}range\ (m\ +\ 1))\ fun\ b\ \ensuremath{\mapsto}\ \ensuremath{\pi}\ a\ b)\ =\ \ensuremath{\mu}\ a)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ensuremath{\forall}\ (b\ :\ Nat),\\
\ \ \ \ \ \ \ \ b\ \ensuremath{\le}\ m\ \ensuremath{\to}\ (sum\ (List.\allowbreak{}range\ (m\ +\ 1))\ fun\ a\ \ensuremath{\mapsto}\ \ensuremath{\pi}\ a\ b)\ =\ \ensuremath{\nu}\ b
\end{leanbox}}
\newcommand{\LeanExpense}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}expense.\allowbreak{}\{u\}\ \{F\ :\ Type\ u\}\\
\ \ [OrderedField\ F]\ (m\ :\ Nat)\ (\ensuremath{\pi}\ :\ Nat\ \ensuremath{\to}\ Nat\ \ensuremath{\to}\ F)\ :\ F\ :=\\
\ \ sum\ (List.\allowbreak{}range\ (m\ +\ 1))\ fun\ a\ \ensuremath{\mapsto}\\
\ \ \ \ sum\ (List.\allowbreak{}range\ (m\ +\ 1))\ fun\ b\ \ensuremath{\mapsto}\ \ensuremath{\pi}\ a\ b\ *\ \ensuremath{\uparrow}(gap\ a\ b)
\end{leanbox}}
\newcommand{\LeanWasserstein}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Wasserstein.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ (m\ :\ Nat)\ (\ensuremath{\mu}\ \ensuremath{\nu}\ :\ Nat\ \ensuremath{\to}\ F)\\
\ \ (t\ :\ F)\ :\ Prop\ :=\\
\ \ (\ensuremath{\exists}\ \ensuremath{\pi},\ Joint\ m\ \ensuremath{\mu}\ \ensuremath{\nu}\ \ensuremath{\pi}\ \ensuremath{\land}\ expense\ m\ \ensuremath{\pi}\ =\ t)\ \ensuremath{\land}\\
\ \ \ \ \ensuremath{\forall}\ (\ensuremath{\pi}\ :\ Nat\ \ensuremath{\to}\ Nat\ \ensuremath{\to}\ F),\ Joint\ m\ \ensuremath{\mu}\ \ensuremath{\nu}\ \ensuremath{\pi}\ \ensuremath{\to}\ t\ \ensuremath{\le}\ expense\ m\ \ensuremath{\pi}
\end{leanbox}}
\newcommand{\LeanTransport}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}Transport.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ :\ Nat\}\\
\ \ (p\ :\ Rule\ F\ ds\ r)\ (\ensuremath{\varepsilon}\ :\ F)\ :\ Prop\ :=\\
\ \ \ensuremath{\forall}\ (x\ y\ :\ List\ Nat),\\
\ \ \ \ x.\allowbreak{}length\ =\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ x.\allowbreak{}sum\ =\ ds.\allowbreak{}sum\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ y.\allowbreak{}length\ =\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ y.\allowbreak{}sum\ =\ ds.\allowbreak{}sum\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ensuremath{\forall}\ (j\ :\ Nat),\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ j\ \ensuremath{<}\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ x[j]?.\allowbreak{}getD\ 0\ =\ y[j]?.\allowbreak{}getD\ 0\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ensuremath{\exists}\ \ensuremath{\pi},\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ Joint\ ds.\allowbreak{}length\ (p.\allowbreak{}law\ x\ j)\ (p.\allowbreak{}law\ y\ j)\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ensuremath{\pi}\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ expense\ ds.\allowbreak{}length\ \ensuremath{\pi}\ \ensuremath{\le}\ \ensuremath{\varepsilon}
\end{leanbox}}
\newcommand{\LeanMeanOptimum}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}MeanOptimum.\allowbreak{}\{u\}\\
\ \ (F\ :\ Type\ u)\ [OrderedField\ F]\ (B\ r\ d\ :\ Nat)\ (v\ :\ F)\ :\ Prop\ :=\\
\ \ (\ensuremath{\forall}\ (ds\ :\ List\ Nat)\ (p\ :\ Rule\ F\ ds\ r)\ (\ensuremath{\varepsilon}\ :\ F),\\
\ \ \ \ \ \ Counts.\allowbreak{}positive\ ds\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ ds.\allowbreak{}sum\ =\ B\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ ds.\allowbreak{}length\ +\ d\ =\ B\ \ensuremath{\to}\ p.\allowbreak{}Variation\ \ensuremath{\varepsilon}\ \ensuremath{\to}\ v\ \ensuremath{\le}\ \ensuremath{\varepsilon})\ \ensuremath{\land}\\
\ \ \ \ \ensuremath{\exists}\ ds\ p,\\
\ \ \ \ \ \ Counts.\allowbreak{}positive\ ds\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ ds.\allowbreak{}sum\ =\ B\ \ensuremath{\land}\ ds.\allowbreak{}length\ +\ d\ =\ B\ \ensuremath{\land}\ p.\allowbreak{}Variation\ v
\end{leanbox}}
\newcommand{\LeanOptimum}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Optimum.\allowbreak{}\{u\}\ (F\ :\ Type\ u)\\
\ \ [OrderedField\ F]\ (B\ r\ d\ :\ Nat)\ (v\ :\ F)\ :\ Prop\ :=\\
\ \ (\ensuremath{\forall}\ (ds\ :\ List\ Nat)\ (p\ :\ Rule\ F\ ds\ r)\ (\ensuremath{\varepsilon}\ :\ F),\\
\ \ \ \ \ \ Counts.\allowbreak{}positive\ ds\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ ds.\allowbreak{}sum\ =\ B\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ ds.\allowbreak{}length\ +\ d\ =\ B\ \ensuremath{\to}\ p.\allowbreak{}Variation\ \ensuremath{\varepsilon}\ \ensuremath{\to}\ v\ \ensuremath{\le}\ \ensuremath{\varepsilon})\ \ensuremath{\land}\\
\ \ \ \ \ensuremath{\exists}\ ds\ p,\\
\ \ \ \ \ \ Counts.\allowbreak{}positive\ ds\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ ds.\allowbreak{}sum\ =\ B\ \ensuremath{\land}\ ds.\allowbreak{}length\ +\ d\ =\ B\ \ensuremath{\land}\ p.\allowbreak{}Transport\ v
\end{leanbox}}
\newcommand{\LeanUniversal}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}universal\ (n\ :\ Nat)\\
\ \ (ds\ :\ List\ Nat)\ :\ Prop\ :=\\
\ \ \ensuremath{\forall}\ (r\ :\ List\ Nat),\\
\ \ \ \ r.\allowbreak{}length\ =\ n\ +\ 1\ \ensuremath{\to}\\
\ \ \ \ \ \ r.\allowbreak{}sum\ =\ ds.\allowbreak{}sum\ \ensuremath{\to}\ \ensuremath{\exists}\ es\ i,\ es.\allowbreak{}Perm\ ds\ \ensuremath{\land}\ Route\ es\ r\ i
\end{leanbox}}
\newcommand{\LeanSmall}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}small\ (t\ :\ Nat)\ (ds\ :\ List\ Nat)\ :\\
\ \ Nat\ :=\\
\ \ (List.\allowbreak{}map\ (fun\ d\ \ensuremath{\mapsto}\ if\ d\ \ensuremath{\le}\ t\ then\ d\ else\ 0)\ ds).\allowbreak{}sum
\end{leanbox}}
\newcommand{\LeanCovers}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}covers\ (n\ :\ Nat)\ (ds\ :\ List\ Nat)\ :\\
\ \ Prop\ :=\\
\ \ \ensuremath{\forall}\ (t\ :\ Nat),\ min\ ds.\allowbreak{}sum\ (n\ *\ t)\ \ensuremath{\le}\ small\ t\ ds
\end{leanbox}}
\newcommand{\LeanCriterion}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}criterion\ (n\ :\ Nat)\\
\ \ (ds\ :\ List\ Nat)\ :\ universal\ n\ ds\ \ensuremath{\leftrightarrow}\ covers\ n\ ds
\end{leanbox}}
\newcommand{\LeanCheckIff}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}check\_\allowbreak{}iff\ (n\ :\ Nat)\\
\ \ (ds\ :\ List\ Nat)\ :\ check\ n\ ds\ =\ true\ \ensuremath{\leftrightarrow}\ universal\ n\ ds
\end{leanbox}}
\newcommand{\LeanSharp}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}sharp\ \{n\ :\ Nat\}\ (hn\ :\ 0\ \ensuremath{<}\ n)\\
\ \ (m\ b\ :\ Nat)\ :\\
\ \ (\ensuremath{\exists}\ ds,\\
\ \ \ \ \ \ ds.\allowbreak{}length\ \ensuremath{\le}\ m\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ ds.\allowbreak{}sum\ =\ b\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ (\ensuremath{\forall}\ (d\ :\ Nat),\ d\ \ensuremath{\in}\ ds\ \ensuremath{\to}\ 0\ \ensuremath{<}\ d)\ \ensuremath{\land}\ universal\ n\ ds)\ \ensuremath{\leftrightarrow}\\
\ \ \ \ b\ \ensuremath{\le}\ capacity\ n\ m
\end{leanbox}}
\newcommand{\LeanUnitsNeeded}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}units\_\allowbreak{}needed\\
\ \ \{ds\ :\ List\ Nat\}\ \{n\ a\ :\ Nat\}\ (h\ :\ universal\ n\ ds)\\
\ \ (ha\ :\ a\ \ensuremath{\in}\ ds)\ (big\ :\ 1\ \ensuremath{<}\ a)\ :\ n\ \ensuremath{\le}\ List.\allowbreak{}count\ 1\ ds
\end{leanbox}}
\newcommand{\LeanTwosUniversal}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}twos\_\allowbreak{}universal\\
\ \ \{B\ d\ n\ :\ Nat\}\ (hd\ :\ 0\ \ensuremath{<}\ d)\ (hB\ :\ 2\ *\ d\ \ensuremath{\le}\ B)\ :\\
\ \ universal\ n\ (parts\ B\ d)\ \ensuremath{\leftrightarrow}\ 2\ *\ d\ +\ n\ \ensuremath{\le}\ B
\end{leanbox}}
\newcommand{\LeanLowerShort}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}lower\_\allowbreak{}short.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ :\ Nat\}\\
\ \ \{\ensuremath{\varepsilon}\ :\ F\}\ \{p\ :\ Rule\ F\ ds\ r\}\ (pos\ :\ Counts.\allowbreak{}positive\ ds)\\
\ \ (hr\ :\ 3\ \ensuremath{\le}\ r)\ (hB\ :\ r\ \ensuremath{<}\ ds.\allowbreak{}sum)\ (h\ :\ p.\allowbreak{}Variation\ \ensuremath{\varepsilon})\ :\\
\ \ \ensuremath{\uparrow}(ds.\allowbreak{}sum\ {-}\ ds.\allowbreak{}length)\ /\\
\ \ \ \ \ \ \ensuremath{\uparrow}(2\ *\ ((ds.\allowbreak{}sum\ {-}\ r\ +\ (r\ {-}\ 2)\ {-}\ 1)\ /\ (r\ {-}\ 2)))\ \ensuremath{\le}\\
\ \ \ \ \ensuremath{\varepsilon}
\end{leanbox}}
\newcommand{\LeanLowerDivisible}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}lower\_\allowbreak{}divisible.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ :\ Nat\}\\
\ \ \{\ensuremath{\varepsilon}\ :\ F\}\ \{p\ :\ Rule\ F\ ds\ r\}\ (pos\ :\ Counts.\allowbreak{}positive\ ds)\\
\ \ (hr\ :\ 3\ \ensuremath{\le}\ r)\ (hB\ :\ r\ \ensuremath{<}\ ds.\allowbreak{}sum)\ (h\ :\ p.\allowbreak{}Variation\ \ensuremath{\varepsilon})\\
\ \ (hd\ :\ r\ {-}\ 2\ \ensuremath{\mid}\ ds.\allowbreak{}sum\ {-}\ 2)\ :\\
\ \ \ensuremath{\uparrow}((ds.\allowbreak{}sum\ {-}\ ds.\allowbreak{}length)\ *\ (r\ {-}\ 2))\ /\ \ensuremath{\uparrow}(2\ *\ (ds.\allowbreak{}sum\ {-}\ r))\ \ensuremath{\le}\ \ensuremath{\varepsilon}
\end{leanbox}}
\newcommand{\LeanLowerSucc}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}lower\_\allowbreak{}succ.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ :\ Nat\}\\
\ \ \{\ensuremath{\varepsilon}\ :\ F\}\ \{p\ :\ Rule\ F\ ds\ r\}\ (pos\ :\ Counts.\allowbreak{}positive\ ds)\\
\ \ (hr\ :\ 3\ \ensuremath{\le}\ r)\ (hB\ :\ r\ \ensuremath{<}\ ds.\allowbreak{}sum)\ (h\ :\ p.\allowbreak{}Variation\ \ensuremath{\varepsilon})\\
\ \ (hd\ :\ r\ {-}\ 2\ \ensuremath{\mid}\ ds.\allowbreak{}sum\ {-}\ r\ +\ 1)\ :\\
\ \ \ensuremath{\uparrow}((ds.\allowbreak{}sum\ {-}\ ds.\allowbreak{}length)\ *\ (r\ {-}\ 2))\ /\\
\ \ \ \ \ \ \ensuremath{\uparrow}(2\ *\ (ds.\allowbreak{}sum\ {-}\ r\ +\ 1))\ \ensuremath{\le}\\
\ \ \ \ \ensuremath{\varepsilon}
\end{leanbox}}
\newcommand{\LeanZeroIff}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}zero\_\allowbreak{}iff.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ :\ Nat\}\\
\ \ (p\ :\ Rule\ F\ ds\ r)\ (pos\ :\ Counts.\allowbreak{}positive\ ds)\ (hr\ :\ 3\ \ensuremath{\le}\ r)\ :\\
\ \ p.\allowbreak{}Variation\ 0\ \ensuremath{\leftrightarrow}\ \ensuremath{\forall}\ (a\ :\ Nat),\ a\ \ensuremath{\in}\ ds\ \ensuremath{\to}\ a\ =\ 1
\end{leanbox}}
\newcommand{\LeanCouplingLower}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}coupling\_\allowbreak{}lower.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ :\ Nat\}\\
\ \ (p\ :\ Rule\ F\ ds\ r)\ (x\ y\ :\ List\ Nat)\ (j\ :\ Nat)\\
\ \ \{\ensuremath{\pi}\ :\ Nat\ \ensuremath{\to}\ Nat\ \ensuremath{\to}\ F\}\\
\ \ (h\ :\ Joint\ ds.\allowbreak{}length\ (p.\allowbreak{}law\ x\ j)\ (p.\allowbreak{}law\ y\ j)\ \ensuremath{\pi})\ :\\
\ \ p.\allowbreak{}mean\ x\ j\ \ensuremath{\le}\ p.\allowbreak{}mean\ y\ j\ +\ expense\ ds.\allowbreak{}length\ \ensuremath{\pi}\ \ensuremath{\land}\\
\ \ \ \ p.\allowbreak{}mean\ y\ j\ \ensuremath{\le}\ p.\allowbreak{}mean\ x\ j\ +\ expense\ ds.\allowbreak{}length\ \ensuremath{\pi}
\end{leanbox}}
\newcommand{\LeanDiffer}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Joint.\allowbreak{}differ.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{m\ :\ Nat\}\ \{\ensuremath{\mu}\ \ensuremath{\nu}\ :\ Nat\ \ensuremath{\to}\ F\}\\
\ \ \{\ensuremath{\pi}\ :\ Nat\ \ensuremath{\to}\ Nat\ \ensuremath{\to}\ F\}\ (h\ :\ Joint\ m\ \ensuremath{\mu}\ \ensuremath{\nu}\ \ensuremath{\pi})\ :\\
\ \ (sum\ (List.\allowbreak{}range\ (m\ +\ 1))\ fun\ a\ \ensuremath{\mapsto}\\
\ \ \ \ \ \ sum\ (List.\allowbreak{}range\ (m\ +\ 1))\ fun\ b\ \ensuremath{\mapsto}\\
\ \ \ \ \ \ \ \ if\ a\ =\ b\ then\ 0\ else\ \ensuremath{\pi}\ a\ b)\ \ensuremath{\le}\\
\ \ \ \ expense\ m\ \ensuremath{\pi}
\end{leanbox}}
\newcommand{\LeanTransportMean}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}Transport.\allowbreak{}variation.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ :\ Nat\}\\
\ \ \{p\ :\ Rule\ F\ ds\ r\}\ \{\ensuremath{\varepsilon}\ :\ F\}\ (h\ :\ p.\allowbreak{}Transport\ \ensuremath{\varepsilon})\ :\\
\ \ p.\allowbreak{}Variation\ \ensuremath{\varepsilon}
\end{leanbox}}
\newcommand{\LeanLaw}{\begin{leanbox}
structure\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Law\ (ds\ :\ List\ Nat)\\
\ \ (r\ N\ :\ Nat)\ :\ Type\\
\ \ choices\ :\ List\ Nat\ \ensuremath{\to}\ List\ (List\ Nat)\\
\ \ size\ :\\
\ \ \ \ \ensuremath{\forall}\ (x\ :\ List\ Nat),\\
\ \ \ \ \ \ x.\allowbreak{}length\ =\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ x.\allowbreak{}sum\ =\ ds.\allowbreak{}sum\ \ensuremath{\to}\ (self.\allowbreak{}choices\ x).\allowbreak{}length\ =\ N\\
\ \ valid\ :\\
\ \ \ \ \ensuremath{\forall}\ (x\ :\ List\ Nat),\\
\ \ \ \ \ \ x.\allowbreak{}length\ =\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ x.\allowbreak{}sum\ =\ ds.\allowbreak{}sum\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ensuremath{\forall}\ (i\ :\ List\ Nat),\ i\ \ensuremath{\in}\ self.\allowbreak{}choices\ x\ \ensuremath{\to}\ Route\ ds\ x\ i
\end{leanbox}}
\newcommand{\LeanLawRule}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Law.\allowbreak{}rule.\allowbreak{}\{u\}\\
\ \ \{ds\ :\ List\ Nat\}\ \{r\ D\ :\ Nat\}\ (F\ :\ Type\ u)\ [OrderedField\ F]\\
\ \ (p\ :\ Law\ ds\ r\ D)\ (hD\ :\ 0\ \ensuremath{<}\ D)\ :\ Rule\ F\ ds\ r
\end{leanbox}}
\newcommand{\LeanLawRuleLaw}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Law.\allowbreak{}rule\_\allowbreak{}law.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ D\ :\ Nat\}\\
\ \ (p\ :\ Law\ ds\ r\ D)\ (hD\ :\ 0\ \ensuremath{<}\ D)\ \{x\ :\ List\ Nat\}\\
\ \ (hx\ :\ x.\allowbreak{}length\ =\ r)\ (sx\ :\ x.\allowbreak{}sum\ =\ ds.\allowbreak{}sum)\ (j\ c\ :\ Nat)\ :\\
\ \ (Law.\allowbreak{}rule\ F\ p\ hD).\allowbreak{}law\ x\ j\ c\ =\\
\ \ \ \ sum\ (List.\allowbreak{}map\ (fun\ x\ \ensuremath{\mapsto}\ List.\allowbreak{}count\ j\ x)\ (p.\allowbreak{}choices\ x))\\
\ \ \ \ \ \ fun\ a\ \ensuremath{\mapsto}\ if\ a\ =\ c\ then\ 1\ /\ \ensuremath{\uparrow}D\ else\ 0
\end{leanbox}}
\newcommand{\LeanTargets}{\begin{leanbox}
structure\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Targets\ (B\ r\ d\ D\ w\ :\ Nat)\ :\\
\ \ Type\\
\ \ fill\ :\ List\ Nat\ \ensuremath{\to}\ List\ Nat\\
\ \ length\ :\\
\ \ \ \ \ensuremath{\forall}\ (x\ :\ List\ Nat),\\
\ \ \ \ \ \ x.\allowbreak{}length\ =\ r\ \ensuremath{\to}\ x.\allowbreak{}sum\ =\ B\ \ensuremath{\to}\ (self.\allowbreak{}fill\ x).\allowbreak{}length\ =\ r\\
\ \ total\ :\\
\ \ \ \ \ensuremath{\forall}\ (x\ :\ List\ Nat),\\
\ \ \ \ \ \ x.\allowbreak{}length\ =\ r\ \ensuremath{\to}\ x.\allowbreak{}sum\ =\ B\ \ensuremath{\to}\ (self.\allowbreak{}fill\ x).\allowbreak{}sum\ =\ D\ *\ d\\
\ \ cap\ :\\
\ \ \ \ \ensuremath{\forall}\ (x\ :\ List\ Nat),\\
\ \ \ \ \ \ x.\allowbreak{}length\ =\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ x.\allowbreak{}sum\ =\ B\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ensuremath{\forall}\ (j\ :\ Nat),\\
\ \ \ \ \ \ \ \ \ \ \ \ j\ \ensuremath{<}\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ (self.\allowbreak{}fill\ x)[j]?.\allowbreak{}getD\ 0\ \ensuremath{\le}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ D\ *\ (x[j]?.\allowbreak{}getD\ 0\ /\ 2)\\
\ \ width\ :\\
\ \ \ \ \ensuremath{\forall}\ (x\ y\ :\ List\ Nat),\\
\ \ \ \ \ \ x.\allowbreak{}length\ =\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ x.\allowbreak{}sum\ =\ B\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ y.\allowbreak{}length\ =\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ y.\allowbreak{}sum\ =\ B\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ensuremath{\forall}\ (j\ :\ Nat),\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ j\ \ensuremath{<}\ r\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ x[j]?.\allowbreak{}getD\ 0\ =\ y[j]?.\allowbreak{}getD\ 0\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ (self.\allowbreak{}fill\ x)[j]?.\allowbreak{}getD\ 0\ \ensuremath{\le}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ (self.\allowbreak{}fill\ y)[j]?.\allowbreak{}getD\ 0\ +\ w
\end{leanbox}}
\newcommand{\LeanParts}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}parts\ (B\ d\ :\ Nat)\ :\\
\ \ List\ Nat\ :=\\
\ \ List.\allowbreak{}replicate\ d\ 2\ ++\ List.\allowbreak{}replicate\ (B\ {-}\ 2\ *\ d)\ 1
\end{leanbox}}
\newcommand{\LeanRoundGet}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}roundVec\_\allowbreak{}get\ (D\ v\ :\ Nat)\\
\ \ (ys\ :\ List\ Nat)\ (j\ :\ Nat)\ :\\
\ \ (roundVec\ D\ v\ ys)[j]?.\allowbreak{}getD\ 0\ =\\
\ \ \ \ (ys[j]?.\allowbreak{}getD\ 0\ +\ ((List.\allowbreak{}take\ j\ ys).\allowbreak{}sum\ +\ v))\ /\ D\ {-}\\
\ \ \ \ \ \ ((List.\allowbreak{}take\ j\ ys).\allowbreak{}sum\ +\ v)\ /\ D
\end{leanbox}}
\newcommand{\LeanRoundMean}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}roundVec\_\allowbreak{}mean\ \{D\ :\ Nat\}\\
\ \ \{ys\ :\ List\ Nat\}\ (hD\ :\ 0\ \ensuremath{<}\ D)\ (j\ :\ Nat)\\
\ \ (hj\ :\ j\ \ensuremath{<}\ ys.\allowbreak{}length)\ :\\
\ \ (List.\allowbreak{}map\ (fun\ v\ \ensuremath{\mapsto}\ (roundVec\ D\ v\ ys)[j]?.\allowbreak{}getD\ 0)\\
\ \ \ \ \ \ \ \ (List.\allowbreak{}range\ D)).\allowbreak{}sum\ =\\
\ \ \ \ ys[j]?.\allowbreak{}getD\ 0
\end{leanbox}}
\newcommand{\LeanRoundSum}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}roundVec\_\allowbreak{}sum\ \{D\ v\ d\ :\ Nat\}\\
\ \ \{ys\ :\ List\ Nat\}\ (hD\ :\ 0\ \ensuremath{<}\ D)\ (hv\ :\ v\ \ensuremath{<}\ D)\\
\ \ (hs\ :\ ys.\allowbreak{}sum\ =\ D\ *\ d)\ :\ (roundVec\ D\ v\ ys).\allowbreak{}sum\ =\ d
\end{leanbox}}
\newcommand{\LeanRoundCap}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}roundVec\_\allowbreak{}cap\ \{D\ v\ c\ :\ Nat\}\\
\ \ \{ys\ :\ List\ Nat\}\ (hD\ :\ 0\ \ensuremath{<}\ D)\ (j\ :\ Nat)\\
\ \ (h\ :\ ys[j]?.\allowbreak{}getD\ 0\ \ensuremath{\le}\ D\ *\ c)\ :\\
\ \ (roundVec\ D\ v\ ys)[j]?.\allowbreak{}getD\ 0\ \ensuremath{\le}\ c
\end{leanbox}}
\newcommand{\LeanRoundPerm}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}roundVec\_\allowbreak{}perm\ \{D\ :\ Nat\}\\
\ \ \{ys\ :\ List\ Nat\}\ (hD\ :\ 0\ \ensuremath{<}\ D)\ (j\ :\ Nat)\\
\ \ (hj\ :\ j\ \ensuremath{<}\ ys.\allowbreak{}length)\ :\\
\ \ (List.\allowbreak{}map\ (fun\ v\ \ensuremath{\mapsto}\ (roundVec\ D\ v\ ys)[j]?.\allowbreak{}getD\ 0)\\
\ \ \ \ \ \ \ \ (List.\allowbreak{}range\ D)).\allowbreak{}Perm\\
\ \ \ \ (List.\allowbreak{}map\ (fun\ v\ \ensuremath{\mapsto}\ (ys[j]?.\allowbreak{}getD\ 0\ +\ v)\ /\ D)\\
\ \ \ \ \ \ (List.\allowbreak{}range\ D))
\end{leanbox}}
\newcommand{\LeanAssignSpec}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}assign\_\allowbreak{}spec\ \{B\ d\ :\ Nat\}\\
\ \ \{x\ z\ :\ List\ Nat\}\ (hz\ :\ z.\allowbreak{}length\ =\ x.\allowbreak{}length)\ (hd\ :\ z.\allowbreak{}sum\ =\ d)\\
\ \ (hB\ :\ x.\allowbreak{}sum\ =\ B)\\
\ \ (hc\ :\\
\ \ \ \ \ensuremath{\forall}\ (j\ :\ Nat),\\
\ \ \ \ \ \ j\ \ensuremath{<}\ x.\allowbreak{}length\ \ensuremath{\to}\ z[j]?.\allowbreak{}getD\ 0\ \ensuremath{\le}\ x[j]?.\allowbreak{}getD\ 0\ /\ 2)\ :\\
\ \ Route\ (parts\ B\ d)\ x\ (assign\ x\ z)\ \ensuremath{\land}\\
\ \ \ \ \ensuremath{\forall}\ (j\ :\ Nat),\\
\ \ \ \ \ \ j\ \ensuremath{<}\ x.\allowbreak{}length\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ List.\allowbreak{}count\ j\ (assign\ x\ z)\ =\\
\ \ \ \ \ \ \ \ \ \ x[j]?.\allowbreak{}getD\ 0\ {-}\ z[j]?.\allowbreak{}getD\ 0
\end{leanbox}}
\newcommand{\LeanSampleSpec}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}sample\_\allowbreak{}spec\\
\ \ \{r\ D\ w\ B\ d\ :\ Nat\}\ (t\ :\ Targets\ B\ r\ d\ D\ w)\ (hD\ :\ 0\ \ensuremath{<}\ D)\\
\ \ (x\ :\ List\ Nat)\ (hx\ :\ x.\allowbreak{}length\ =\ r)\ (sx\ :\ x.\allowbreak{}sum\ =\ B)\\
\ \ (v\ :\ Nat)\ (hv\ :\ v\ \ensuremath{<}\ D)\ :\\
\ \ have\ z\ :=\ roundVec\ D\ v\ (t.\allowbreak{}fill\ x);\\
\ \ Route\ (parts\ B\ d)\ x\ (assign\ x\ z)\ \ensuremath{\land}\\
\ \ \ \ \ensuremath{\forall}\ (j\ :\ Nat),\\
\ \ \ \ \ \ j\ \ensuremath{<}\ x.\allowbreak{}length\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ List.\allowbreak{}count\ j\ (assign\ x\ z)\ =\\
\ \ \ \ \ \ \ \ \ \ x[j]?.\allowbreak{}getD\ 0\ {-}\ z[j]?.\allowbreak{}getD\ 0
\end{leanbox}}
\newcommand{\LeanCyclic}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}cyclic\ \{r\ D\ w\ B\ d\ :\ Nat\}\\
\ \ (t\ :\ Targets\ B\ r\ d\ D\ w)\ (hD\ :\ 0\ \ensuremath{<}\ D)\ (hd\ :\ 2\ *\ d\ \ensuremath{\le}\ B)\ :\\
\ \ Law\ (parts\ B\ d)\ r\ D\ :=\\
\ \ \{\\
\ \ \ \ choices\ :=\ fun\ x\ \ensuremath{\mapsto}\\
\ \ \ \ \ \ List.\allowbreak{}map\ (fun\ v\ \ensuremath{\mapsto}\ assign\ x\ (roundVec\ D\ v\ (t.\allowbreak{}fill\ x)))\\
\ \ \ \ \ \ \ \ (List.\allowbreak{}range\ D),\\
\ \ \ \ size\ :=\ \ensuremath{\cdots},\ valid\ :=\ \ensuremath{\cdots}\ \}
\end{leanbox}}
\newcommand{\LeanCount}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Counts.\allowbreak{}count\ (j\ :\ Nat)\\
\ \ (paths\ :\ List\ (List\ Nat))\ :\ Nat\ :=\\
\ \ (List.\allowbreak{}map\ (fun\ x\ \ensuremath{\mapsto}\ List.\allowbreak{}count\ j\ x)\ paths).\allowbreak{}sum
\end{leanbox}}
\newcommand{\LeanCyclicMean}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}cyclic\_\allowbreak{}mean\\
\ \ \{r\ D\ w\ B\ d\ :\ Nat\}\ (t\ :\ Targets\ B\ r\ d\ D\ w)\ (hD\ :\ 0\ \ensuremath{<}\ D)\\
\ \ (hd\ :\ 2\ *\ d\ \ensuremath{\le}\ B)\ (x\ :\ List\ Nat)\ (hx\ :\ x.\allowbreak{}length\ =\ r)\\
\ \ (sx\ :\ x.\allowbreak{}sum\ =\ B)\ (j\ :\ Nat)\ (hj\ :\ j\ \ensuremath{<}\ r)\ :\\
\ \ Counts.\allowbreak{}count\ j\ ((cyclic\ t\ hD\ hd).\allowbreak{}choices\ x)\ +\\
\ \ \ \ \ \ (t.\allowbreak{}fill\ x)[j]?.\allowbreak{}getD\ 0\ =\\
\ \ \ \ D\ *\ x[j]?.\allowbreak{}getD\ 0
\end{leanbox}}
\newcommand{\LeanCyclicWasserstein}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}cyclic\_\allowbreak{}wasserstein.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{r\ B\ d\ w\ D\ :\ Nat\}\\
\ \ (t\ :\ Targets\ B\ r\ d\ D\ w)\ (hD\ :\ 0\ \ensuremath{<}\ D)\ (hd\ :\ 2\ *\ d\ \ensuremath{\le}\ B)\\
\ \ (x\ y\ :\ List\ Nat)\ (hx\ :\ x.\allowbreak{}length\ =\ r)\ (sx\ :\ x.\allowbreak{}sum\ =\ B)\\
\ \ (hy\ :\ y.\allowbreak{}length\ =\ r)\ (sy\ :\ y.\allowbreak{}sum\ =\ B)\ (j\ :\ Nat)\ (hj\ :\ j\ \ensuremath{<}\ r)\\
\ \ (eq\ :\ x[j]?.\allowbreak{}getD\ 0\ =\ y[j]?.\allowbreak{}getD\ 0)\ :\\
\ \ Wasserstein\ (parts\ B\ d).\allowbreak{}length\\
\ \ \ \ ((Law.\allowbreak{}rule\ F\ (cyclic\ t\ hD\ hd)\ hD).\allowbreak{}law\ x\ j)\\
\ \ \ \ ((Law.\allowbreak{}rule\ F\ (cyclic\ t\ hD\ hd)\ hD).\allowbreak{}law\ y\ j)\\
\ \ \ \ (\ensuremath{\uparrow}(gap\ ((t.\allowbreak{}fill\ x)[j]?.\allowbreak{}getD\ 0)\ ((t.\allowbreak{}fill\ y)[j]?.\allowbreak{}getD\ 0))\ /\\
\ \ \ \ \ \ \ensuremath{\uparrow}D)
\end{leanbox}}
\newcommand{\LeanCyclicRule}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}cyclic\_\allowbreak{}rule.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{r\ B\ d\ w\ D\ :\ Nat\}\\
\ \ (t\ :\ Targets\ B\ r\ d\ D\ w)\ (hD\ :\ 0\ \ensuremath{<}\ D)\ (hd\ :\ 2\ *\ d\ \ensuremath{\le}\ B)\ :\\
\ \ (Law.\allowbreak{}rule\ F\ (cyclic\ t\ hD\ hd)\ hD).\allowbreak{}Transport\ (\ensuremath{\uparrow}w\ /\ \ensuremath{\uparrow}D)
\end{leanbox}}
\newcommand{\LeanIntervalSums}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}intervalSums\\
\ \ (g\ :\ Nat\ \ensuremath{\to}\ Nat)\ (D\ d\ t\ k\ :\ Nat)\ (x\ :\ List\ Nat)\\
\ \ (lo\ :\ D\ +\ t\ *\ x.\allowbreak{}length\ \ensuremath{\le}\ (List.\allowbreak{}map\ g\ x).\allowbreak{}sum)\\
\ \ (hi\ :\ (List.\allowbreak{}map\ g\ x).\allowbreak{}sum\ \ensuremath{\le}\ D\ +\ 2\ *\ (t\ +\ k))\ :\\
\ \ (List.\allowbreak{}map\ (endpoint\ g\ D\ d\ (t\ +\ k))\ x).\allowbreak{}sum\ \ensuremath{\le}\ D\ *\ d\ \ensuremath{\land}\\
\ \ \ \ D\ *\ d\ \ensuremath{\le}\ (List.\allowbreak{}map\ (endpoint\ g\ D\ d\ t)\ x).\allowbreak{}sum
\end{leanbox}}
\newcommand{\LeanGreedySpec}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}greedy\_\allowbreak{}spec\\
\ \ \{L\ U\ :\ Nat\ \ensuremath{\to}\ Nat\}\ (le\ :\ \ensuremath{\forall}\ (v\ :\ Nat),\ L\ v\ \ensuremath{\le}\ U\ v)\ (n\ :\ Nat)\\
\ \ (x\ :\ List\ Nat)\ (lo\ :\ (List.\allowbreak{}map\ L\ x).\allowbreak{}sum\ \ensuremath{\le}\ n)\\
\ \ (hi\ :\ n\ \ensuremath{\le}\ (List.\allowbreak{}map\ U\ x).\allowbreak{}sum)\ :\\
\ \ have\ y\ :=\ greedy\ L\ U\ (n\ {-}\ (List.\allowbreak{}map\ L\ x).\allowbreak{}sum)\ x;\\
\ \ y.\allowbreak{}length\ =\ x.\allowbreak{}length\ \ensuremath{\land}\\
\ \ \ \ y.\allowbreak{}sum\ =\ n\ \ensuremath{\land}\\
\ \ \ \ \ \ \ensuremath{\forall}\ (j\ :\ Nat),\\
\ \ \ \ \ \ \ \ j\ \ensuremath{<}\ x.\allowbreak{}length\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ L\ (x[j]?.\allowbreak{}getD\ 0)\ \ensuremath{\le}\ y[j]?.\allowbreak{}getD\ 0\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ y[j]?.\allowbreak{}getD\ 0\ \ensuremath{\le}\ U\ (x[j]?.\allowbreak{}getD\ 0)
\end{leanbox}}
\newcommand{\LeanLinearTargets}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}linearTargets\ \{B\ r\ d\ :\ Nat\}\\
\ \ (hr\ :\ 3\ \ensuremath{\le}\ r)\ (hB\ :\ r\ \ensuremath{<}\ B)\ (hd\ :\ 2\ *\ d\ \ensuremath{\le}\ B\ {-}\ r)\ :\\
\ \ Targets\ B\ r\ d\ (2\ *\ (B\ {-}\ r))\ (d\ *\ (r\ {-}\ 2))
\end{leanbox}}
\newcommand{\LeanLinearRule}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}linear\_\allowbreak{}rule.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{r\ B\ d\ :\ Nat\}\ (hr\ :\ 3\ \ensuremath{\le}\ r)\\
\ \ (hB\ :\ r\ \ensuremath{<}\ B)\ (hd\ :\ 2\ *\ d\ \ensuremath{\le}\ B\ {-}\ r)\ :\\
\ \ (Law.\allowbreak{}rule\ F\ (cyclic\ (linearTargets\ hr\ hB\ hd)\ \ensuremath{\cdots}\ \ensuremath{\cdots})\\
\ \ \ \ \ \ \ \ \ensuremath{\cdots}).\allowbreak{}Transport\\
\ \ \ \ (\ensuremath{\uparrow}(d\ *\ (r\ {-}\ 2))\ /\ \ensuremath{\uparrow}(2\ *\ (B\ {-}\ r)))
\end{leanbox}}
\newcommand{\LeanOptimumDivisible}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}optimum\_\allowbreak{}divisible.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{r\ B\ d\ :\ Nat\}\ (hr\ :\ 3\ \ensuremath{\le}\ r)\\
\ \ (hB\ :\ r\ \ensuremath{<}\ B)\ (hd\ :\ 2\ *\ d\ \ensuremath{\le}\ B\ {-}\ r)\ (div\ :\ r\ {-}\ 2\ \ensuremath{\mid}\ B\ {-}\ 2)\ :\\
\ \ Optimum\ F\ B\ r\ d\ (\ensuremath{\uparrow}(d\ *\ (r\ {-}\ 2))\ /\ \ensuremath{\uparrow}(2\ *\ (B\ {-}\ r)))
\end{leanbox}}
\newcommand{\LeanParityTargets}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}parityTargets\ \{B\ r\ d\ :\ Nat\}\\
\ \ (hr\ :\ 3\ \ensuremath{\le}\ r)\ (hB\ :\ r\ \ensuremath{<}\ B)\ (he\ :\ r\ \%\ 2\ =\ 0)\ (ho\ :\ B\ \%\ 2\ =\ 1)\\
\ \ (hd\ :\ 2\ *\ d\ \ensuremath{\le}\ B\ {-}\ r\ +\ 1)\ :\\
\ \ Targets\ B\ r\ d\ (2\ *\ (B\ {-}\ r\ +\ 1))\ (d\ *\ (r\ {-}\ 2))
\end{leanbox}}
\newcommand{\LeanParityRule}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}parity\_\allowbreak{}rule.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{r\ B\ d\ :\ Nat\}\ (hr\ :\ 3\ \ensuremath{\le}\ r)\\
\ \ (hB\ :\ r\ \ensuremath{<}\ B)\ (he\ :\ r\ \%\ 2\ =\ 0)\ (ho\ :\ B\ \%\ 2\ =\ 1)\\
\ \ (hd\ :\ 2\ *\ d\ \ensuremath{\le}\ B\ {-}\ r\ +\ 1)\ :\\
\ \ (Law.\allowbreak{}rule\ F\ (cyclic\ (parityTargets\ hr\ hB\ he\ ho\ hd)\ \ensuremath{\cdots}\ \ensuremath{\cdots})\\
\ \ \ \ \ \ \ \ \ensuremath{\cdots}).\allowbreak{}Transport\\
\ \ \ \ (\ensuremath{\uparrow}(d\ *\ (r\ {-}\ 2))\ /\ \ensuremath{\uparrow}(2\ *\ (B\ {-}\ r\ +\ 1)))
\end{leanbox}}
\newcommand{\LeanOptimumEven}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}optimum\_\allowbreak{}even.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{r\ B\ d\ :\ Nat\}\ (hr\ :\ 3\ \ensuremath{\le}\ r)\\
\ \ (hB\ :\ r\ \ensuremath{<}\ B)\ (he\ :\ r\ \%\ 2\ =\ 0)\ (hd\ :\ 2\ *\ d\ \ensuremath{\le}\ B\ {-}\ r\ +\ 1)\\
\ \ (div\ :\ r\ {-}\ 2\ \ensuremath{\mid}\ B\ {-}\ r\ +\ 1)\ :\\
\ \ Optimum\ F\ B\ r\ d\ (\ensuremath{\uparrow}(d\ *\ (r\ {-}\ 2))\ /\ \ensuremath{\uparrow}(2\ *\ (B\ {-}\ r\ +\ 1)))
\end{leanbox}}
\newcommand{\LeanFourRecipients}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}optimum\_\allowbreak{}four\_\allowbreak{}recipients.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{B\ d\ :\ Nat\}\ (hB\ :\ 5\ \ensuremath{\le}\ B)\\
\ \ (ho\ :\ B\ \%\ 2\ =\ 1)\ (hd\ :\ 2\ *\ d\ \ensuremath{\le}\ B\ {-}\ 3)\ :\\
\ \ Optimum\ F\ B\ 4\ d\ (\ensuremath{\uparrow}d\ /\ \ensuremath{\uparrow}(B\ {-}\ 3))
\end{leanbox}}
\newcommand{\LeanLowerNine}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}lower\_\allowbreak{}nine.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{\ensuremath{\varepsilon}\ :\ F\}\\
\ \ \{p\ :\ Rule\ F\ ds\ 5\}\ (pos\ :\ Counts.\allowbreak{}positive\ ds)\\
\ \ (hB\ :\ ds.\allowbreak{}sum\ =\ 9)\ (h\ :\ p.\allowbreak{}Variation\ \ensuremath{\varepsilon})\ :\\
\ \ \ensuremath{\uparrow}(4\ *\ (ds.\allowbreak{}sum\ {-}\ ds.\allowbreak{}length))\ /\ \ensuremath{\uparrow}14\ \ensuremath{\le}\ \ensuremath{\varepsilon}
\end{leanbox}}
\newcommand{\LeanNineScore}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}nineScore\ (v\ :\ Nat)\ :\ Nat\ :=\\
\ \ if\ v\ \ensuremath{<}\ 2\ then\ 0\ else\ if\ v\ \ensuremath{<}\ 5\ then\ v\ +\ 4\ else\ 14
\end{leanbox}}
\newcommand{\LeanNineTargets}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}nineTargets\ \{d\ :\ Nat\}\\
\ \ (hd\ :\ d\ \ensuremath{\le}\ 2)\ :\ Targets\ 9\ 5\ d\ 14\ (4\ *\ d)
\end{leanbox}}
\newcommand{\LeanOptimumNine}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}optimum\_\allowbreak{}nine.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{d\ :\ Nat\}\ (hd\ :\ d\ \ensuremath{\le}\ 2)\ :\\
\ \ Optimum\ F\ 9\ 5\ d\ (\ensuremath{\uparrow}(4\ *\ d)\ /\ \ensuremath{\uparrow}14)
\end{leanbox}}
\newcommand{\LeanLowerSix}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}lower\_\allowbreak{}six.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{\ensuremath{\varepsilon}\ :\ F\}\\
\ \ \{p\ :\ Rule\ F\ ds\ 5\}\ (pos\ :\ Counts.\allowbreak{}positive\ ds)\\
\ \ (hB\ :\ ds.\allowbreak{}sum\ =\ 6)\ (hd\ :\ ds.\allowbreak{}length\ =\ 5)\ (h\ :\ p.\allowbreak{}Variation\ \ensuremath{\varepsilon})\ :\\
\ \ 2\ /\ 3\ \ensuremath{\le}\ \ensuremath{\varepsilon}
\end{leanbox}}
\newcommand{\LeanSixTargets}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}sixTargets\ :\\
\ \ Targets\ 6\ 5\ 1\ 6\ 4
\end{leanbox}}
\newcommand{\LeanOptimumSix}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}optimum\_\allowbreak{}six.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ :\ Optimum\ F\ 6\ 5\ 1\ (2\ /\ 3)
\end{leanbox}}
\newcommand{\LeanTwosBoundary}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}twos\_\allowbreak{}boundary.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{r\ :\ Nat\}\ \{\ensuremath{\varepsilon}\ :\ F\}\ \{B\ d\ :\ Nat\}\\
\ \ \{p\ :\ Rule\ F\ (parts\ B\ d)\ r\}\ (hr\ :\ 3\ \ensuremath{\le}\ r)\ (hB\ :\ r\ \ensuremath{<}\ B)\\
\ \ (edge\ :\ 2\ *\ d\ =\ B\ {-}\ r\ +\ 1)\ (h\ :\ p.\allowbreak{}Variation\ \ensuremath{\varepsilon})\ :\ 1\ /\ 2\ \ensuremath{\le}\ \ensuremath{\varepsilon}
\end{leanbox}}
\newcommand{\LeanTenMean}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}tenMean\ (x\ :\ List\ Nat)\\
\ \ (j\ :\ Nat)\ :\ Nat\ :=\\
\ \ min\ 28\ (4\ *\ x[j]?.\allowbreak{}getD\ 0\ {-}\ if\ 0\ \ensuremath{\in}\ x\ then\ 6\ else\ 4)
\end{leanbox}}
\newcommand{\LeanTenLaw}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}tenLaw\ :\\
\ \ Law\ [3,\ 2,\ 2,\ 1,\ 1,\ 1]\ 3\ 7
\end{leanbox}}
\newcommand{\LeanTenMarginal}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}ten\_\allowbreak{}marginal\ (x\ :\ List\ Nat)\\
\ \ (hx\ :\ x.\allowbreak{}length\ =\ 3)\ (hs\ :\ x.\allowbreak{}sum\ =\ 10)\ (j\ :\ Nat)\\
\ \ (hj\ :\ j\ \ensuremath{<}\ 3)\ :\\
\ \ (List.\allowbreak{}map\ (fun\ x\ \ensuremath{\mapsto}\ List.\allowbreak{}count\ j\ x)\ (tenLaw.\allowbreak{}choices\ x)).\allowbreak{}Perm\\
\ \ \ \ (List.\allowbreak{}map\ (fun\ v\ \ensuremath{\mapsto}\ x[j]?.\allowbreak{}getD\ 0\ {-}\ (tenMean\ x\ j\ +\ v)\ /\ 7)\\
\ \ \ \ \ \ (List.\allowbreak{}range\ 7))
\end{leanbox}}
\newcommand{\LeanOptimumTen}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}optimum\_\allowbreak{}ten.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ :\ Optimum\ F\ 10\ 3\ 4\ (2\ /\ 7)
\end{leanbox}}
\newcommand{\LeanFourUnits}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}optimum\_\allowbreak{}four\_\allowbreak{}units.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ :\ Optimum\ F\ 4\ 3\ 1\ (1\ /\ 2)
\end{leanbox}}
\newcommand{\LeanThreeNeeded}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}three\_\allowbreak{}needed.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\\
\ \ \{p\ :\ Rule\ F\ ds\ 3\}\ (pos\ :\ Counts.\allowbreak{}positive\ ds)\\
\ \ (hB\ :\ 5\ \ensuremath{\le}\ ds.\allowbreak{}sum)\\
\ \ (hd\ :\ ds.\allowbreak{}sum\ {-}\ 3\ \ensuremath{<}\ 2\ *\ (ds.\allowbreak{}sum\ {-}\ ds.\allowbreak{}length))\\
\ \ (h\ :\\
\ \ \ \ p.\allowbreak{}Variation\\
\ \ \ \ \ \ (\ensuremath{\uparrow}(ds.\allowbreak{}sum\ {-}\ ds.\allowbreak{}length)\ /\ \ensuremath{\uparrow}(2\ *\ (ds.\allowbreak{}sum\ {-}\ 3))))\ :\\
\ \ 3\ \ensuremath{\in}\ ds
\end{leanbox}}
\newcommand{\LeanTenUnique}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}ten\_\allowbreak{}unique.\allowbreak{}\{u\}\ \{F\ :\ Type\ u\}\\
\ \ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ :\\
\ \ (\ensuremath{\exists}\ p,\\
\ \ \ \ \ \ Counts.\allowbreak{}positive\ ds\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ ds.\allowbreak{}sum\ =\ 10\ \ensuremath{\land}\ ds.\allowbreak{}length\ =\ 6\ \ensuremath{\land}\ p.\allowbreak{}Variation\ (2\ /\ 7))\ \ensuremath{\leftrightarrow}\\
\ \ \ \ ds.\allowbreak{}Perm\ [3,\ 2,\ 2,\ 1,\ 1,\ 1]
\end{leanbox}}
\newcommand{\LeanAverage}{\begin{leanbox}
def\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}average.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ :\ Nat\}\\
\ \ (p\ :\ Rule\ F\ ds\ r)\ (s\ :\ List\ Nat)\ (k\ :\ Nat)\ :\ F\ :=\\
\ \ (sum\ (orders\ r)\ fun\ l\ \ensuremath{\mapsto}\\
\ \ \ \ \ \ p.\allowbreak{}mean\ (List.\allowbreak{}map\ (at\textquotesingle{}\ s)\ l)\ (List.\allowbreak{}idxOf\ k\ l))\ /\\
\ \ \ \ \ensuremath{\uparrow}(orders\ r).\allowbreak{}length
\end{leanbox}}
\newcommand{\LeanAverageClose}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}average\_\allowbreak{}close.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ :\ Nat\}\\
\ \ \{\ensuremath{\varepsilon}\ :\ F\}\ \{p\ :\ Rule\ F\ ds\ r\}\ (h\ :\ p.\allowbreak{}Variation\ \ensuremath{\varepsilon})\\
\ \ (s\ t\ :\ List\ Nat)\ (hs\ :\ s.\allowbreak{}length\ =\ r)\ (bs\ :\ s.\allowbreak{}sum\ =\ ds.\allowbreak{}sum)\\
\ \ (ht\ :\ t.\allowbreak{}length\ =\ r)\ (bt\ :\ t.\allowbreak{}sum\ =\ ds.\allowbreak{}sum)\ (k\ m\ :\ Nat)\\
\ \ (hk\ :\ k\ \ensuremath{<}\ r)\ (hm\ :\ m\ \ensuremath{<}\ r)\\
\ \ (e\ :\ s[k]?.\allowbreak{}getD\ 0\ =\ t[m]?.\allowbreak{}getD\ 0)\ :\\
\ \ p.\allowbreak{}average\ s\ k\ \ensuremath{\le}\ p.\allowbreak{}average\ t\ m\ +\ \ensuremath{\varepsilon}
\end{leanbox}}
\newcommand{\LeanAverageBound}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Rule.\allowbreak{}average\_\allowbreak{}bound.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{ds\ :\ List\ Nat\}\ \{r\ :\ Nat\}\\
\ \ (p\ :\ Rule\ F\ ds\ r)\ (s\ :\ List\ Nat)\ (hs\ :\ s.\allowbreak{}length\ =\ r)\\
\ \ (bs\ :\ s.\allowbreak{}sum\ =\ ds.\allowbreak{}sum)\ (w\ :\ Nat\ \ensuremath{\to}\ F)\ (c\ :\ F)\\
\ \ (h\ :\\
\ \ \ \ \ensuremath{\forall}\ (i\ :\ List\ Nat),\\
\ \ \ \ \ \ Route\ ds\ s\ i\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ c\ \ensuremath{\le}\\
\ \ \ \ \ \ \ \ \ \ sum\ (List.\allowbreak{}range\ r)\ fun\ k\ \ensuremath{\mapsto}\\
\ \ \ \ \ \ \ \ \ \ \ \ w\ k\ *\ \ensuremath{\uparrow}(List.\allowbreak{}count\ k\ i))\ :\\
\ \ c\ \ensuremath{\le}\ sum\ (List.\allowbreak{}range\ r)\ fun\ k\ \ensuremath{\mapsto}\ w\ k\ *\ p.\allowbreak{}average\ s\ k
\end{leanbox}}
\newcommand{\LeanRow}{\begin{leanbox}
structure\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}Row\ :\ Type\\
\ \ r\ :\ Nat\\
\ \ B\ :\ Nat\\
\ \ values\ :\ List\ (Nat\ \ensuremath{\times}\ Nat)
\end{leanbox}}
\newcommand{\LeanTableSize}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}table\_\allowbreak{}size\ :\\
\ \ (List.\allowbreak{}map\ (fun\ w\ \ensuremath{\mapsto}\ w.\allowbreak{}values.\allowbreak{}length)\ table).\allowbreak{}sum\ =\ 75
\end{leanbox}}
\newcommand{\LeanTableOptimum}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}table\_\allowbreak{}optimum.\allowbreak{}\{u\}\\
\ \ \{F\ :\ Type\ u\}\ [OrderedField\ F]\ \{w\ :\ Row\}\ (hw\ :\ w\ \ensuremath{\in}\ table)\\
\ \ \{k\ :\ Nat\}\ \{v\ :\ Nat\ \ensuremath{\times}\ Nat\}\ (hk\ :\ w.\allowbreak{}values[k]?\ =\ some\ v)\ :\\
\ \ MeanOptimum\ F\ w.\allowbreak{}B\ w.\allowbreak{}r\ (k\ +\ 1)\ (\ensuremath{\uparrow}v.\allowbreak{}fst\ /\ \ensuremath{\uparrow}v.\allowbreak{}snd)
\end{leanbox}}
\newcommand{\LeanTableEnd}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}table\_\allowbreak{}end\ \{ds\ :\ List\ Nat\}\\
\ \ \{d\ :\ Nat\}\ \{w\ :\ Row\}\ (hw\ :\ w\ \ensuremath{\in}\ table)\\
\ \ (hd\ :\ w.\allowbreak{}values.\allowbreak{}length\ \ensuremath{<}\ d)\ (hB\ :\ ds.\allowbreak{}sum\ =\ w.\allowbreak{}B)\\
\ \ (len\ :\ ds.\allowbreak{}length\ +\ d\ =\ w.\allowbreak{}B)\ :\ \ensuremath{\neg}universal\ (w.\allowbreak{}r\ {-}\ 1)\ ds
\end{leanbox}}
\newcommand{\LeanThreeNeededFour}{\begin{leanbox}
theorem\ Coordination.\allowbreak{}Denominations.\allowbreak{}Minimax.\allowbreak{}three\_\allowbreak{}needed\_\allowbreak{}four\\
\ \ \{ds\ :\ List\ Nat\}\ \{B\ d\ :\ Nat\}\\
\ \ (h\ :\ B\ =\ 10\ \ensuremath{\land}\ d\ =\ 4\ \ensuremath{\lor}\ B\ =\ 12\ \ensuremath{\land}\ d\ =\ 5)\\
\ \ (pos\ :\ Counts.\allowbreak{}positive\ ds)\ (hB\ :\ ds.\allowbreak{}sum\ =\ B)\\
\ \ (len\ :\ ds.\allowbreak{}length\ +\ d\ =\ B)\ (all\ :\ universal\ 3\ ds)\ :\ 3\ \ensuremath{\in}\ ds
\end{leanbox}}

%% file: axioms.tex
\newcommand{\AxLower}{P, C, Q}
\newcommand{\AxRound}{P, C, Q}
\newcommand{\AxFirst}{P, C, Q}
\newcommand{\AxSecond}{P, C, Q}
\newcommand{\AxNine}{P, C, Q}
\newcommand{\AxThree}{P, C, Q}
\newcommand{\AxTable}{P, C, Q}
\newcommand{\AxKnown}{P, C, Q}
\newcommand{\NumBoxes}{83}

%% file: abstract.tex
A budget of $B$ units is cut into $B - d$ positive integer parts before the amounts owed to $r$ recipients are
known; each part goes whole to one recipient, and every vector of non-negative integer amounts summing to $B$
must be paid exactly. For $r \ge 3$ and $d > 0$, some recipient's expected number of parts depends on the amounts
owed to others. The variation of a randomized assignment rule is the largest difference, over a recipient and two
demand vectors that agree in its amount, between its expected numbers of parts. We prove that for $r \ge 3$ and
$B > r$ every such multiset and rule have variation at least \mbox{$d / (2\lceil (B-r)/(r-2) \rceil)$}. We
present a rule, systematic sampling with one uniform offset over $d$ twos and $B - 2d$ ones, that attains this
bound when $r - 2$ divides $B - r$ and $2d \le B - r$, and when $r$ is even, $r - 2$ divides $B - r + 1$ and
$2d \le B - r + 1$; the same value is optimal in 1-Wasserstein distance between laws of the part count. Outside
these families the bound can be unattainable ($r = 5$, $B = 9$, $d \in \{1, 2\}$) and a part of size three
necessary ($r = 3$, $B = 10$, $d = 4$). We also determine 75 optima in mean for $r \le 6$, $B \le 13$ by linear
programming with exact primal and dual certificates. All results, certificates included, are machine-checked in Lean~4
for probability laws and couplings with weights in an arbitrary ordered field.

%% file: figures/chain.tex
\begin{tikzpicture}[x=1.4cm,y=1.55cm]
\foreach \q in {0,...,8} \draw[black!13] (-0.3,\q/4) -- (10.45,\q/4);
\draw[->] (-0.3,0) -- (-0.3,2.34);
\foreach \y/\t in {0/0,0.5/{1/2},1/1,1.5/{3/2},2/2} \node[lbl,anchor=east] at (-0.38,\y) {$\t$};
\node[lbl,rotate=90,anchor=south] at (-0.86,1.0) {expected saving of the first recipient};
\foreach \j/\h in {0/0,1/0,2/0.25,3/0.5,4/0.75,5/1,6/1.25,7/1.5,8/1.75,9/2,10/2} \coordinate (p\j) at (\j,\h);
\draw[black!45,line width=1.1pt] (p0) -- (p1);
\draw[black!45,line width=1.1pt,densely dashed] (p9) -- (p10);
\foreach \a/\b in {2/3,4/5,6/7,8/9} \draw[line width=1.1pt] (p\a) -- (p\b);
\foreach \a/\b in {1/2,3/4,5/6,7/8} \draw[line width=1.1pt,densely dashed] (p\a) -- (p\b);
\foreach \j in {0,...,10} \node[pt] at (p\j) {};
\node[lbl,anchor=south west] at ($(p0)+(-0.1,0.06)$) {$(1,0,6)$};
\foreach \j/\v in {2/{(2,0,5)},4/{(3,0,4)},6/{(4,0,3)},8/{(5,0,2)},10/{(6,0,1)}}
  \node[lbl,anchor=south east] at ($(p\j)+(0.08,0.05)$) {$\v$};
\foreach \j/\v in {1/{(1,1,5)},3/{(2,1,4)},5/{(3,1,3)},7/{(4,1,2)},9/{(5,1,1)}}
  \node[lbl,anchor=north west] at ($(p\j)+(-0.08,-0.05)$) {$\v$};
\node[lbl,anchor=north west,text=black!60] at (-0.22,-0.24) {free: the first recipient is owed 1};
\node[lbl,anchor=south east,text=black!60] at (10.45,2.3) {free: the last recipient is owed 1};
\draw[line width=1.1pt] (0.15,1.92) -- (0.8,1.92);
\node[lbl,anchor=west] at (0.9,1.92) {same first amount: the first recipient's saving moves by at most $\varepsilon$};
\draw[line width=1.1pt,densely dashed] (0.15,1.62) -- (0.8,1.62);
\node[lbl,anchor=west] at (0.9,1.62) {same last amount: both recipients' savings move by at most $\varepsilon$};
\draw[decorate,decoration={brace,amplitude=4pt}] (10.6,2) -- (10.6,0);
\node[lbl,anchor=west] at (10.72,1.0) {$d = 2$};
\end{tikzpicture}

%% file: figures/rounding.tex
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(0.75,0.55)},x=0.6cm,y=1.45cm]
\node[lbl,anchor=west] at (-0.9,2.42) {\textbf{(a)}};
\fill[black!18] (1,0) -- (5,2) -- (5.5,2) -- (1.5,0) -- cycle;
\draw[->] (0,0) -- (7.55,0);
\draw[->] (0,0) -- (0,2.3);
\foreach \v in {0,...,7} {\draw (\v,0) -- (\v,-0.04); \node[lbl,anchor=north] at (\v,-0.06) {\v};}
\foreach \y in {0,1,2} {\draw (0,\y) -- (-0.1,\y); \node[lbl,anchor=east] at (-0.14,\y) {\y};}
\node[lbl,anchor=north] at (3.75,-0.3) {amount $v$};
\node[lbl,rotate=90,anchor=south] at (-0.62,1.0) {expected number of twos};
\draw (0,0) -- (1,0) -- (5,2) -- (7,2);
\draw (1.5,0) -- (5.5,2);
\foreach \v/\u in {2/0.5,3/1,4/1.5,5/2} \node[pt] at (\v,\u) {};
\foreach \v/\l in {2/0.25,3/0.75,4/1.25,5/1.75} \node[opt] at (\v,\l) {};
\foreach \v/\l in {0/0,1/0,6/2,7/2} \node[pt] at (\v,\l) {};
\node[lbl,anchor=south east] at (3.05,1.08) {$U(v)$};
\node[lbl,anchor=north west] at (3.55,0.98) {$L(v)$};
\draw[<->,line width=0.6pt] (4.5,1.5) -- (4.5,1.75);
\draw[black!55] (4.6,1.6) -- (6.0,1.36);
\node[lbl,anchor=west] at (6.02,1.34) {$\tfrac14$};
\end{scope}
\begin{scope}[shift={(6.15,0.55)},x=2.0cm,y=1cm]
\node[lbl,anchor=west] at (-0.2,3.51) {\textbf{(b)}};
\node[lbl,anchor=west] at (0.08,3.12) {$x = (2,2,3)$,\ \ targets $(\tfrac12, \tfrac12, 1)$};
\draw[fill=white] (0,2.45) rectangle (0.5,2.85);
\draw[fill=white] (0.5,2.45) rectangle (1,2.85);
\draw[fill=white] (1,2.45) rectangle (2,2.85);
\fill[pattern=north east lines] (0.25,2.45) rectangle (0.5,2.85);
\draw (0,2.45) rectangle (0.5,2.85);
\node[lbl] at (0.1,2.65) {1};
\node[lbl] at (0.6,2.65) {2};
\node[lbl] at (1.1,2.65) {3};
\foreach \x in {0.75,1.75} \node[pt] at (\x,2.65) {};
\foreach \x in {0.375,1.375} \node[opt] at (\x,2.65) {};
\node[lbl,anchor=west] at (2.06,2.8) {\tikz[baseline=-0.6ex]\node[pt]{};\,$(0,1,1)$};
\node[lbl,anchor=west] at (2.06,2.5) {\tikz[baseline=-0.6ex]\node[opt]{};\,$(1,0,1)$};
\node[lbl,anchor=west] at (0.08,1.97) {$x' = (2,0,5)$,\ \ targets $(\tfrac14, 0, \tfrac74)$};
\draw[fill=white] (0,1.3) rectangle (0.25,1.7);
\draw[fill=white] (0.25,1.3) rectangle (2,1.7);
\node[lbl] at (0.1,1.5) {1};
\node[lbl] at (1.1,1.5) {3};
\foreach \x in {0.75,1.75} \node[pt] at (\x,1.5) {};
\foreach \x in {0.375,1.375} \node[opt] at (\x,1.5) {};
\node[lbl,anchor=west] at (2.06,1.65) {\tikz[baseline=-0.6ex]\node[pt]{};\,$(0,0,2)$};
\node[lbl,anchor=west] at (2.06,1.35) {\tikz[baseline=-0.6ex]\node[opt]{};\,$(0,0,2)$};
\draw (0,0.78) -- (2,0.78);
\foreach \k in {0,...,16} \draw (\k/8,0.78) -- (\k/8,0.72);
\foreach \x/\t in {0/0,0.5/{\tfrac12},1/1,1.5/{\tfrac32},2/2} {\draw (\x,0.78) -- (\x,0.66); \node[lbl,anchor=north] at (\x,0.64) {$\t$};}
\node[lbl,anchor=west] at (0.0,0.02) {grid points $j - V$:\ \ \tikz[baseline=-0.6ex]\node[pt]{};\,$V = \tfrac14$\quad \tikz[baseline=-0.6ex]\node[opt]{};\,$V = \tfrac58$};
\end{scope}
\begin{scope}[shift={(12.55,0.28)},x=0.64cm,y=0.345cm]
\node[lbl,anchor=west] at (-1.05,10.98) {\textbf{(c)}};
\tikzset{w/.style={draw,fill=white,minimum width=0.64cm,minimum height=0.345cm,inner sep=0pt,font=\scriptsize},
  lg/.style={w,fill=black!14},dg/.style={w,fill=black!36}}
\foreach \d in {1,...,7} \node[lbl] at (\d-0.5,10.45) {\d};
\node[lbl,anchor=west] at (2.6,11.1) {compression $d$};
\node[lbl,rotate=90,anchor=south] at (-1.0,5) {budget $B$};
\foreach \B/\row in {4/9,5/8,6/7,7/6,8/5,9/4,10/3,11/2,12/1,13/0} \node[lbl,anchor=east] at (-0.12,\row+0.5) {\B};
\foreach \row/\d/\s/\t in {
  9/1/w/{1/2},
  8/1/w/{1/4},
  7/1/w/{1/6}, 7/2/dg/{1/2},
  6/1/w/{1/8}, 6/2/w/{1/4}, 6/3/dg/{1/2},
  5/1/w/{1/10}, 5/2/w/{1/5}, 5/3/dg/{1/2},
  4/1/w/{1/12}, 4/2/w/{1/6}, 4/3/w/{1/4}, 4/4/dg/{1/2},
  3/1/w/{1/14}, 3/2/w/{1/7}, 3/3/w/{3/14}, 3/4/lg/{2/7}, 3/5/dg/{1/2},
  2/1/w/{1/16}, 2/2/w/{1/8}, 2/3/w/{3/16}, 2/4/w/{1/4}, 2/5/dg/{1/2}, 2/6/dg/{1/2},
  1/1/w/{1/18}, 1/2/w/{1/9}, 1/3/w/{1/6}, 1/4/w/{2/9}, 1/5/lg/{5/18}, 1/6/dg/{1/2},
  0/1/w/{1/20}, 0/2/w/{1/10}, 0/3/w/{3/20}, 0/4/w/{1/5}, 0/5/w/{1/4}, 0/6/lg/{3/10}, 0/7/dg/{1/2}}
  \node[\s] at (\d-0.5,\row+0.5) {\t};
\end{scope}
\end{tikzpicture}

%% file: related.tex
\para{Multisets that pay every demand.} Patt-Shamir, Tsiounis and Frankel~\cite{pattshamir2000exact} introduced
the $k$-payment problem: to represent a budget of $N$ units by coins so that any $k$ exact payments of total at
most $N$ can be made from disjoint sets of the coins. They characterize the solutions, show that every solution
has at least $k H_{\lfloor N/k \rfloor}$ coins, where $H_j$ is the $j$th harmonic number, with equality for
infinitely many $N$ and $k$, and give an algorithm that finds a smallest solution, from which the payments can be
made one at a time as they arrive. Our generating multisets are
their solutions for $k = r - 1$, and \eqref{eq:criterion} is their condition written for sorted parts. Jones and
Carlsson~\cite{jones2019generating} pose the same question as that of a smallest partition that generates all
partitions with at most $r$ parts, and solve it by a greedy construction. For two recipients these are the
complete partitions of Park~\cite{park1998complete}, in which every amount up to the total is a sum of parts and
which are the finite form of the complete sequences of Brown~\cite{brown1961complete}; the perfect partitions of MacMahon~\cite{macmahon1886perfect} ask in addition that the
sum be unique. The complete partitions of $n$ are counted by sequence A126796 of the OEIS~\cite{oeis}, and for
three recipients the largest budget that $m$ parts generate grows with $m$ by the terms of sequence A005428. In all of these works the
question is whether an assignment exists. The assignment is deterministic, and nothing is asked about what a
recipient can infer from it. We take the generating multisets as given; the criterion is not a contribution of
this paper, which only includes a machine-checked proof of it.

\para{Rounding with a fixed sum.} Step~2 of Section~\ref{sec:upper} is systematic sampling with unequal
probabilities: cumulative totals and one uniform start~\cite{madow1949systematic}. Grimmett~\cite{grimmett2004apportionment}
uses it, after a random permutation, to apportion seats so that every state receives its quota rounded down or up
and its exact quota in expectation; G\"olz, Peters and Procaccia~\cite{golz2022apportionment} and Correa et
al.~\cite{correa2024monotone} study monotonicity properties of randomized apportionment rules, which compare the
outcomes at two inputs. The dependent rounding of Srinivasan~\cite{srinivasan2001levelsets} and Gandhi et
al.~\cite{gandhi2006dependent} adds negative correlation, which systematic sampling does not have in general and
which we do not need. We use only that the marginal law of each coordinate is the two-point law of its target,
whatever the other targets are. The rounding is known. What is new here is its input, the target intervals of
Step~1.

\para{Denominations and what an observer sees.} Electronic cash in the line of Chaum~\cite{chaum1983blind} is issued in coins of fixed denominations, and
divisible coins were introduced so that a wallet need not hold many of them~\cite{okamoto1992universal}. In transaction mixing, Maurer, Neudecker and Florian~\cite{maurer2017coinjoin}
split outputs so that several mappings between inputs and outputs are consistent with the public amounts, and Ni,
Cheng and Chen~\cite{ni2022mixing} minimize the number of parts of such a decomposition under an anonymity
condition and show that this minimization is NP-hard. WabiSabi~\cite{ficsor2021wabisabi} replaces fixed denominations by
credentials over committed amounts and leaves the choice of output amounts open. CashFusion~\cite{cashfusion}
abandons equal amounts, lets a participant have outputs of arbitrary amounts in any number, and pads each
participant's submission with blank components to a fixed number, which hides from the other participants how many
inputs and outputs it has. In the mixing protocols the amounts are known when the parts are cut, and the observer
sees parts of all participants and asks which of them belong together. Here the parts are
cut before the demand is known, and the observer is a recipient who sees its own amount and its own count.

\para{What is new.} We found no earlier statement of the question of Section~\ref{sec:model} or of a bound on
it. New are the objective, the lower bound of Result~\ref{res:lower}, the target intervals that attain it in two
families (Results~\ref{res:first} and~\ref{res:second}), and the two separations (Results~\ref{res:nine}
and~\ref{res:three}). Known are the criterion~\eqref{eq:criterion} and the rounding of Result~\ref{res:round},
whose statement for the 1-Wasserstein distance is an elementary property of the two-point laws.

%% file: appendix.tex
\section{Machine-checked Lean 4 statements}\label{app:statements}

This appendix reproduces the Lean~4 declarations behind Section~\ref{sec:proved}, in \NumBoxes{} boxes. They were
not typed by hand. The program \texttt{ExtractTheorems.lean} imports the compiled modules, checks for each declaration that it is defined in the module
named and that its axioms are among \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and prints
it with Lean's own printer; the text between two rules is that output. A theorem is printed as its statement,
with named hypotheses and without its proof, and $\cdots$ in a statement stands for a proof term that Lean's
printer omits. A definition is printed with its body, except \lean{words}, the instance for the rational numbers,
\lean{Law.rule}, the four constructions of targets and the rule \lean{tenLaw}, which are printed as their types. An
inductive type, a structure or a class is printed with its constructors or fields. Table~\ref{tab:sources} gives the Git
blob identifier (SHA-1) of each source file. The
modules were compiled with Lean 4.37.1 on 26 December 2026. The source files are in the archive deposited with
this paper, with a program, \texttt{check.py}, that rebuilds them and compares the printed statements, the
certificates and the two tables of Appendix~\ref{app:lp} with the copies used here.

\begin{table}[ht]
\caption{Source files of the statements, with their Git blob identifiers and the number of statement boxes
taken from each. Module \texttt{M} is \texttt{proofs/Coordination/M.lean} in the archive and
\texttt{Coordination.M} in Lean.}\label{tab:sources}
\centering\fontsize{6.1}{7.6}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}llr@{}}
\toprule
Module & Git blob identifier (SHA-1) & Boxes \\
\midrule
\input{sources} 
\bottomrule
\end{tabular}
\end{table}

\para{Names.} The Lean development uses its own names, which the body of the paper replaces by the terms of
Section~\ref{sec:model}.
\begin{itemize}
\item \lean{Route ds x i}: the assignment \lean{i}, a list with the recipient of each part of the list \lean{ds}
  in order, pays the demand vector \lean{x}. \lean{Counts.positive ds}: every part is positive.
  \lean{Counts.count j l}: the number of parts given to recipient \lean{j}, summed over a list \lean{l} of
  assignments.
\item \lean{OrderedField F}: the axioms of a totally ordered field, with the convention $0^{-1} = 0$.
  \lean{sum l f} is the sum of \lean{f} over the list \lean{l}. An arrow $\uparrow$ is the image of a natural number in
  \lean{F}.
\item \lean{Rule F ds r}: an allocation rule. \lean{words r m} lists the sequences of $m$ entries below $r$, among which
  are all assignments of $m$ parts. \lean{p.mean x j} is $\E_x C_j$, \lean{p.law x j} is the law of $C_j$ at \lean{x},
  and \lean{p.Variation }$\eps$ and \lean{p.Transport }$\eps$ say that the variation in mean and in 1-Wasserstein
  distance is at most $\eps$.
\item \lean{gap a b}: $|a - b|$. \lean{Joint m }$\mu$~$\nu$~$\pi$: the weights $\pi$ are a coupling of the laws $\mu$ and
  $\nu$ on $\{0, \dots, m\}$, and \lean{expense m }$\pi$ is its expected distance.
  \lean{Wasserstein m }$\mu$~$\nu$~\lean{t}: $W_1(\mu, \nu) = {}$\lean{t}.
\item \lean{Law ds r D}: $D$ equally likely assignments \lean{choices x} for every demand vector, and \lean{Law.rule} the
  allocation rule that they form.
\item \lean{Optimum F B r d v}: $\eps^*(B, r, d) = \eps^*_W(B, r, d) = {}$\lean{v}. \lean{MeanOptimum F B r d v}:
  $\eps^*(B, r, d) = {}$\lean{v}.
\item \lean{universal n ds}: the list \lean{ds} is generating for \lean{n + 1} recipients; this \lean{n} is the
  number $r - 1$ of payments and not the $n$ of Section~\ref{sec:model}. \lean{check n ds} is the
  test~\eqref{eq:criterion} on the sorted list, and \lean{covers} an equivalent condition on the parts of size at
  most $t$, for every $t$. \lean{capacity n m} is the largest budget that $m$ parts can generate.
\item \lean{Targets B r d D w}: targets as numerators over $D$. \lean{fill x} is $D\,y(x)$; \lean{total} is
  \ref{t:sum}; \lean{cap} is \ref{t:cap}; \lean{width} says that the targets of a recipient at two demand vectors
  with the same amount differ by at most $w/D$. \lean{linearTargets}, \lean{parityTargets}, \lean{nineTargets} and
  \lean{sixTargets} are the targets of Sections~\ref{sec:upper} and~\ref{sec:beyond}, and \lean{nineScore} gives the ends of the
  intervals for $r = 5$, $B = 9$ in units of $d/14$. \lean{endpoint g D d t v} is $d\,\min(D, \max(0, g(v) - t))$,
  an end
  of an interval as a numerator over $D$, and \lean{greedy L U s x} fills the intervals in the order of the
  indices; \lean{intervalSums} and \lean{greedy\_spec} are the two halves of Step~1.
\item \lean{parts B d}: $d$ twos followed by $B - 2d$ ones. \lean{roundVec D v ys}: the numbers $Z_i$
  of~\eqref{eq:round} for the numerators \lean{ys} and the offset $v/D$; \lean{roundVec\_get} is \eqref{eq:round}.
  \lean{assign x z}: the assignment that gives recipient $j$ the number $z_j$ of twos and $x_j - 2z_j$ ones.
  \lean{cyclic t}: the rule of Result~\ref{res:round} for the targets \lean{t}.
\item \lean{tenMean x j}: seven times the expected saving of recipient $j$ at $x$ under the rule \lean{tenLaw}
  for the parts $3, 2, 2, 1, 1, 1$.
\item \lean{p.average s k}: the expected count of the recipient in position $k$ of \lean{s}, averaged over all
  permutations of the recipients (Appendix~\ref{app:lp}); \lean{at' s} is the function $k \mapsto s_k$.
\item \lean{Row}: a row of Table~\ref{tab:lp}, with its optima for $d = 1, 2, \dots$ as numerators and denominators.
  \lean{table} is the list of all rows.
\end{itemize}

\para{The model.}
\LeanRoute \LeanPositive \LeanOrderedField \LeanRatField \LeanSum \LeanWords \LeanMemWords \LeanRule \LeanExpect
\LeanMean \LeanVariation \LeanLawOfCount \LeanGap \LeanJoint \LeanExpense \LeanWasserstein \LeanTransport
\LeanMeanOptimum \LeanOptimum

\para{Generating multisets (known).}
\LeanUniversal \LeanSmall \LeanCovers \LeanCriterion \LeanCheckIff \LeanSharp \LeanUnitsNeeded \LeanTwosUniversal

\para{Result~\ref{res:lower}.}
\LeanLowerShort \LeanLowerDivisible \LeanLowerSucc \LeanZeroIff

\para{Result~\ref{res:round}.}
\LeanCouplingLower \LeanDiffer \LeanTransportMean \LeanLaw \LeanLawRule \LeanLawRuleLaw
\LeanTargets \LeanParts \LeanRoundGet \LeanRoundSum \LeanRoundCap \LeanRoundPerm \LeanRoundMean \LeanAssignSpec
\LeanSampleSpec \LeanCyclic \LeanCount \LeanCyclicMean \LeanCyclicWasserstein \LeanCyclicRule

\para{Result~\ref{res:first}.}
\LeanIntervalSums \LeanGreedySpec \LeanLinearTargets \LeanLinearRule \LeanOptimumDivisible

\para{Result~\ref{res:second}.}
\LeanParityTargets \LeanParityRule \LeanOptimumEven \LeanFourRecipients

\para{Result~\ref{res:nine}.}
\LeanLowerNine \LeanNineScore \LeanNineTargets \LeanOptimumNine \LeanLowerSix \LeanSixTargets \LeanOptimumSix

\para{Result~\ref{res:three}.}
\LeanTwosBoundary \LeanTenMean \LeanTenLaw \LeanTenMarginal \LeanOptimumTen \LeanFourUnits \LeanThreeNeeded
\LeanTenUnique

\para{Result~\ref{res:table}.}
\LeanAverage \LeanAverageClose \LeanAverageBound \LeanRow \LeanTableSize \LeanTableOptimum \LeanTableEnd
\LeanThreeNeededFour

\section{Exact linear-programming frontier}\label{app:lp}

\begin{table*}[!t]
\begin{minipage}[t]{0.39\textwidth}
\caption{The optimum $\eps^*(B, r, d)$ for every $d \ge 1$ that admits a generating multiset; $n$ is
$\ce{(B-r)/(r-2)}$. Entries in bold equal the lower bound $d/(2n)$ of Result~\ref{res:lower}. All entries are machine-checked
(Result~\ref{res:table}).}\label{tab:lp}
\centering\footnotesize\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}rrr*{7}{c}@{}}
\toprule
 & & & \multicolumn{7}{c}{$d$} \\
\cmidrule(l){4-10}
$r$ & $B$ & $n$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 \\
\midrule
\input{lp-table} 
\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{0.57\textwidth}
\caption{The rule for the parts $\{3, 2, 2, 1, 1, 1\}$ with $r = 3$ and $B = 10$. For each demand vector with
$x_1 \le x_2 \le x_3$: seven times the expected savings, and the seven equally likely assignments in the form
$k\colon p_1 \,|\, p_2 \,|\, p_3$, where $k$ of the seven give recipient $i$ the parts listed in $p_i$
(a dot for none). Other demand vectors are treated by permuting the recipients.}\label{tab:ten}
\centering\footnotesize\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lll@{}}
\toprule
Demand vector & $7\,\E S_i$ & Assignments \\
\midrule
\input{ten-rule} 
\bottomrule
\end{tabular}
\end{minipage}
\end{table*}

\para{The linear program.} Fix a generating multiset $P$. For a demand vector $x$ let $\mathcal{C}(x)$ be the
finite set of the vectors of part counts $(c_1, \dots, c_r)$ of the assignments that pay $x$. The variation in
mean depends on $\rho_x$ only through the law $q_x$ that it induces on $\mathcal{C}(x)$, and every law on
$\mathcal{C}(x)$ is induced by some $\rho_x$. The least variation in mean of an allocation rule for $P$ is
therefore the value of the linear program
\begin{align*}
  \text{minimize}\quad & \eps \\
  \text{subject to}\quad & q_x \text{ is a probability vector on } \mathcal{C}(x) \text{ for every } x, \\
  & \ell_{i,v} \;\le\; \sum_{c \in \mathcal{C}(x)} q_x(c)\, c_i \;\le\; \ell_{i,v} + \eps \\
  & \qquad\text{for every } x \text{ and } i, \text{ with } v = x_i ,
\end{align*}
in the variables $q_x$, $\ell_{i,v}$ and $\eps$, and $\eps^*(B, r, d)$ is the least of these values over the
finitely many generating partitions of $B$ into $B - d$ parts.

\para{Symmetry.} A smaller program has the same value. Averaging a rule over the permutations of the recipients, applied
to demand vector and assignment together, does not increase its variation, because each difference of expected counts of
the averaged rule is an average of such differences of the original rule (\lean{Rule.average\_close}). So one demand
vector for each multiset of amounts suffices, $\ell$ depends on $v$ alone, and of an assignment only the average count
over the recipients with equal amounts matters; conversely, permuting those recipients at random gives a rule with
exactly these averages.

\para{Certificates.} The program \texttt{alloc\_lp.py} in the source archive solves the smaller program for every
partition in exact rational arithmetic, by the dual simplex method with Bland's rule, and writes for every entry of
Table~\ref{tab:lp} two certificates as natural numbers. The \emph{upper} certificate is a rule for one multiset: for each
demand vector up to order a list of assignments with integer weights of a common sum. The \emph{lower} certificate has a
part for every multiset of $B - d$ positive parts. For a multiset that is not generating it names a demand vector that no
assignment pays. For a generating one it gives weights $u_{x,i}$ for a few demand vectors $x$ such that at each amount
$v$ the weights $u_{x,i}$ with $x_i = v$ sum to zero, and a number $c_x$ that bounds $\sum_i u_{x,i} C_i$ from below over
all assignments that pay $x$. For the permutation-averaged rule above, whose variation is still at most $\eps$, the
expected counts at one amount lie in an interval of length $\eps$, so
\[
  \sum_x c_x \;\le\; \sum_{x, i} u_{x,i}\, \E_x C_i \;\le\; \eps \sum_{x, i} \max(0, u_{x,i}) ,
\]
which is weak duality. The checker of the certificates is a Boolean function in Lean on natural numbers, proved sound for
rules over every ordered field. Lean's kernel evaluates it on all 75 pairs, without compiled code and without an axiom for
it, in about fifteen seconds. The program that finds the certificates is not trusted.

\para{What the table shows beyond the results.} For $r = 5$ the lower bound is attained at $B = 7$ and, for
$d \le 2$, at $B = 10$, in neither family, and it is not attained at $B = 6$ and $B = 9$. For
$r = 4$ it is attained at every entry of the table, at $(B, d) = (10, 4)$ and $(12, 5)$ only by multisets with a
part of size three. For $r = 3$ the entries that are not bold all equal $1/2$.

\para{The rule for $\{3, 2, 2, 1, 1, 1\}$.} Table~\ref{tab:ten} gives the rule of Result~\ref{res:three}(b):
seven assignments for each demand vector, of which one is drawn uniformly. Each saving has the expectation given
in Section~\ref{sec:beyond} and is supported on the floor and the ceiling of that expectation, so that two
demand vectors with the same
amount give laws of the count at 1-Wasserstein distance at most $2/7$, as in~\ref{r:w1}. The table is generated
from the Lean definition of \lean{tenLaw}.

%% file: sources.tex
\texttt{Denominations} & \texttt{b6bfd255038546cd4926058d826ba7b59539b676} & 9 \\
\texttt{DenominationsModel} & \texttt{f2d68c097b11bc0951894b50133ce508f6bf09f9} & 2 \\
\texttt{DenominationsLower} & \texttt{37d064e8f282f079903d69754fec718107c94461} & 0 \\
\texttt{DenominationsTargets} & \texttt{613a019ef6476be6d2cca74217ec6ef822b01a7d} & 6 \\
\texttt{DenominationsOffset} & \texttt{6b30982bb8058bd1cc266587417c62e19caf79af} & 5 \\
\texttt{DenominationsRoutes} & \texttt{028a4a9f1ce1efe0f68b087285425e88e485574b} & 2 \\
\texttt{DenominationsTransport} & \texttt{5276d9f9fb9e72142aee20d5ab0489afa211b502} & 4 \\
\texttt{DenominationsTen} & \texttt{1d54239c20cd5df7e5f7b980c79aa52b0aa1116e} & 3 \\
\texttt{DenominationsMinimax} & \texttt{5d63baabdc7391230856651489935b6695489d36} & 0 \\
\texttt{DenominationsField} & \texttt{47aa25bb841506df2623cf28d277256a705c75ce} & 3 \\
\texttt{DenominationsRule} & \texttt{507f4d72b88b35689d8336089103bb5415114c8f} & 16 \\
\texttt{DenominationsGeneral} & \texttt{126d47ef68993c3477db67b545bdb2c4bc95c852} & 7 \\
\texttt{DenominationsSymmetry} & \texttt{48f8138109bfbd3bdfa591196e83f5e4863d1167} & 3 \\
\texttt{DenominationsOptima} & \texttt{e4a47890b5286e85f0581adda946c21ea4db323b} & 16 \\
\texttt{DenominationsEnumeration} & \texttt{93b5586b73e067121694b49a8fbd036199b53bd7} & 0 \\
\texttt{DenominationsDuality} & \texttt{72edebf8b8e2b928a1c23c1cfc87c91b597664da} & 0 \\
\texttt{DenominationsTickets} & \texttt{f6b741d1486b30986ede8ed5634a0dda525f1144} & 0 \\
\texttt{DenominationsCertificates} & \texttt{720c44a5e7f10cd6c435c40eb2ad5b04f680b57e} & 1 \\
\texttt{DenominationsTableThree} & \texttt{468900ae4388f7b55dd05f5178d389d2641cdb8d} & 0 \\
\texttt{DenominationsTableMore} & \texttt{182de4e22140698fd3a10f9a2e512c486f432d36} & 0 \\
\texttt{DenominationsTable} & \texttt{e40ea7ff8073948197f1422233444762bfab6e49} & 6 \\
\texttt{DenominationsMinimaxAudit} & \texttt{fe05d5ecb4a3b80d314c2d1b66d68163759037c5} & 0 \\

%% file: lp-table.tex
3 & 4 & 1 & $\mathbf{1/2}$ &  &  &  &  &  &  \\
 & 5 & 2 & $\mathbf{1/4}$ &  &  &  &  &  &  \\
 & 6 & 3 & $\mathbf{1/6}$ & $1/2$ &  &  &  &  &  \\
 & 7 & 4 & $\mathbf{1/8}$ & $\mathbf{1/4}$ & $1/2$ &  &  &  &  \\
 & 8 & 5 & $\mathbf{1/10}$ & $\mathbf{1/5}$ & $1/2$ &  &  &  &  \\
 & 9 & 6 & $\mathbf{1/12}$ & $\mathbf{1/6}$ & $\mathbf{1/4}$ & $1/2$ &  &  &  \\
 & 10 & 7 & $\mathbf{1/14}$ & $\mathbf{1/7}$ & $\mathbf{3/14}$ & $\mathbf{2/7}$ & $1/2$ &  &  \\
 & 11 & 8 & $\mathbf{1/16}$ & $\mathbf{1/8}$ & $\mathbf{3/16}$ & $\mathbf{1/4}$ & $1/2$ & $1/2$ &  \\
 & 12 & 9 & $\mathbf{1/18}$ & $\mathbf{1/9}$ & $\mathbf{1/6}$ & $\mathbf{2/9}$ & $\mathbf{5/18}$ & $1/2$ &  \\
 & 13 & 10 & $\mathbf{1/20}$ & $\mathbf{1/10}$ & $\mathbf{3/20}$ & $\mathbf{1/5}$ & $\mathbf{1/4}$ & $\mathbf{3/10}$ & $1/2$ \\
\addlinespace[3pt]
4 & 5 & 1 & $\mathbf{1/2}$ &  &  &  &  &  &  \\
 & 6 & 1 & $\mathbf{1/2}$ &  &  &  &  &  &  \\
 & 7 & 2 & $\mathbf{1/4}$ & $\mathbf{1/2}$ &  &  &  &  &  \\
 & 8 & 2 & $\mathbf{1/4}$ & $\mathbf{1/2}$ &  &  &  &  &  \\
 & 9 & 3 & $\mathbf{1/6}$ & $\mathbf{1/3}$ & $\mathbf{1/2}$ &  &  &  &  \\
 & 10 & 3 & $\mathbf{1/6}$ & $\mathbf{1/3}$ & $\mathbf{1/2}$ & $\mathbf{2/3}$ &  &  &  \\
 & 11 & 4 & $\mathbf{1/8}$ & $\mathbf{1/4}$ & $\mathbf{3/8}$ & $\mathbf{1/2}$ &  &  &  \\
 & 12 & 4 & $\mathbf{1/8}$ & $\mathbf{1/4}$ & $\mathbf{3/8}$ & $\mathbf{1/2}$ & $\mathbf{5/8}$ &  &  \\
\addlinespace[3pt]
5 & 6 & 1 & $2/3$ &  &  &  &  &  &  \\
 & 7 & 1 & $\mathbf{1/2}$ &  &  &  &  &  &  \\
 & 8 & 1 & $\mathbf{1/2}$ & $\mathbf{1}$ &  &  &  &  &  \\
 & 9 & 2 & $2/7$ & $4/7$ &  &  &  &  &  \\
 & 10 & 2 & $\mathbf{1/4}$ & $\mathbf{1/2}$ & $1$ &  &  &  &  \\
 & 11 & 2 & $\mathbf{1/4}$ & $\mathbf{1/2}$ & $\mathbf{3/4}$ & $\mathbf{1}$ &  &  &  \\
\addlinespace[3pt]
6 & 10 & 1 & $\mathbf{1/2}$ & $\mathbf{1}$ &  &  &  &  &  \\

%% file: ten-rule.tex
$(0,0,10)$ & $0, 0, 28$ & $7\colon\ \cdot\,|\,\cdot\,|\,322111$ \\
$(0,1,9)$ & $0, 0, 28$ & $7\colon\ \cdot\,|\,1\,|\,32211$ \\
$(0,2,8)$ & $0, 2, 26$ & $5\colon\ \cdot\,|\,11\,|\,3221 \qquad 2\colon\ \cdot\,|\,2\,|\,32111$ \\
$(0,3,7)$ & $0, 6, 22$ & $6\colon\ \cdot\,|\,21\,|\,3211 \qquad 1\colon\ \cdot\,|\,111\,|\,322$ \\
$(0,4,6)$ & $0, 10, 18$ & $4\colon\ \cdot\,|\,211\,|\,321 \qquad 3\colon\ \cdot\,|\,22\,|\,3111$ \\
$(0,5,5)$ & $0, 14, 14$ & $7\colon\ \cdot\,|\,221\,|\,311$ \\
$(1,1,8)$ & $0, 0, 28$ & $7\colon\ 1\,|\,1\,|\,3221$ \\
$(1,2,7)$ & $0, 4, 24$ & $4\colon\ 1\,|\,2\,|\,3211 \qquad 3\colon\ 1\,|\,11\,|\,322$ \\
$(1,3,6)$ & $0, 8, 20$ & $6\colon\ 1\,|\,21\,|\,321 \qquad 1\colon\ 1\,|\,3\,|\,2211$ \\
$(1,4,5)$ & $0, 12, 16$ & $5\colon\ 1\,|\,22\,|\,311 \qquad 2\colon\ 1\,|\,211\,|\,32$ \\
$(2,2,6)$ & $4, 4, 20$ & $3\colon\ 2\,|\,11\,|\,321 \qquad 3\colon\ 11\,|\,2\,|\,321 \qquad 1\colon\ 2\,|\,2\,|\,3111$ \\
$(2,3,5)$ & $4, 8, 16$ & $4\colon\ 2\,|\,21\,|\,311 \qquad 2\colon\ 11\,|\,21\,|\,32 \qquad 1\colon\ 11\,|\,3\,|\,221$ \\
$(2,4,4)$ & $4, 12, 12$ & $3\colon\ 11\,|\,22\,|\,31 \qquad 2\colon\ 2\,|\,31\,|\,211 \qquad 2\colon\ 2\,|\,211\,|\,31$ \\
$(3,3,4)$ & $8, 8, 12$ & $5\colon\ 21\,|\,21\,|\,31 \qquad 1\colon\ 3\,|\,21\,|\,211 \qquad 1\colon\ 21\,|\,3\,|\,211$ \\

%% file: main.bbl
\begin{thebibliography}{10}

\bibitem{chaum1983blind}
D.~Chaum.
\newblock Blind signatures for untraceable payments.
\newblock In D.~Chaum, R.~L. Rivest, and A.~T. Sherman, editors, {\em Advances
  in Cryptology: Proceedings of {CRYPTO} '82}, pages 199--203. Plenum Press,
  New York, 1983.

\bibitem{okamoto1992universal}
T.~Okamoto and K.~Ohta.
\newblock Universal electronic cash.
\newblock In J.~Feigenbaum, editor, {\em Advances in Cryptology -- {CRYPTO}
  '91}, volume 576 of {\em Lecture Notes in Computer Science}, pages 324--337.
  Springer, 1992.

\bibitem{jones2019generating}
B.~Jones and J.~G. Carlsson.
\newblock Minimum size generating partitions and their application to demand
  fulfillment optimization problems, 2019.
\newblock arXiv:1909.09363.

\bibitem{pattshamir2000exact}
B.~Patt-Shamir, Y.~Tsiounis, and Y.~Frankel.
\newblock Exact analysis of exact change: The $k$-payment problem.
\newblock {\em SIAM Journal on Discrete Mathematics}, 13(4):436--453, 2000.

\bibitem{demoura2021lean4}
L.~de~Moura and S.~Ullrich.
\newblock The {Lean} 4 theorem prover and programming language.
\newblock In {\em Automated Deduction -- {CADE} 28}, volume 12699 of {\em
  Lecture Notes in Computer Science}, pages 625--635. Springer, 2021.

\bibitem{park1998complete}
S.~K. Park.
\newblock Complete partitions.
\newblock {\em The Fibonacci Quarterly}, 36(4):354--360, 1998.

\bibitem{villani2009optimal}
C.~Villani.
\newblock {\em Optimal Transport: Old and New}, volume 338 of {\em Grundlehren
  der mathematischen Wissenschaften}.
\newblock Springer, 2009.

\bibitem{madow1949systematic}
W.~G. Madow.
\newblock On the theory of systematic sampling, {II}.
\newblock {\em The Annals of Mathematical Statistics}, 20(3):333--354, 1949.

\bibitem{brown1961complete}
J.~L. Brown, Jr.
\newblock Note on complete sequences of integers.
\newblock {\em The American Mathematical Monthly}, 68(6):557--560, 1961.

\bibitem{macmahon1886perfect}
P.~A. MacMahon.
\newblock Certain special partitions of numbers.
\newblock {\em The Quarterly Journal of Pure and Applied Mathematics},
  21:367--373, 1886.

\bibitem{oeis}
{OEIS Foundation Inc.}
\newblock {The On-Line Encyclopedia of Integer Sequences}, 2026.
\newblock Sequences A126796 (\url{https://oeis.org/A126796}) and A005428
  (\url{https://oeis.org/A005428}), read on 26 December 2026.

\bibitem{grimmett2004apportionment}
G.~Grimmett.
\newblock Stochastic apportionment.
\newblock {\em The American Mathematical Monthly}, 111(4):299--307, 2004.

\bibitem{golz2022apportionment}
P.~G{\"o}lz, D.~Peters, and A.~D. Procaccia.
\newblock In this apportionment lottery, the house always wins.
\newblock {\em Operations Research}, 74(1):390--407, 2026.

\bibitem{correa2024monotone}
J.~Correa, P.~G{\"o}lz, U.~Schmidt-Kraepelin, J.~Tucker-Foltz, and V.~Verdugo.
\newblock Monotone randomized apportionment.
\newblock {\em Operations Research}, 74(5):2797--2818, 2026.

\bibitem{srinivasan2001levelsets}
A.~Srinivasan.
\newblock Distributions on level-sets with applications to approximation
  algorithms.
\newblock In {\em Proceedings of the 42nd {IEEE} Symposium on Foundations of
  Computer Science ({FOCS})}, pages 588--597. IEEE, 2001.

\bibitem{gandhi2006dependent}
R.~Gandhi, S.~Khuller, S.~Parthasarathy, and A.~Srinivasan.
\newblock Dependent rounding and its applications to approximation algorithms.
\newblock {\em Journal of the ACM}, 53(3):\mbox{324--360}, 2006.

\bibitem{maurer2017coinjoin}
F.~K. Maurer, T.~Neudecker, and M.~Florian.
\newblock Anonymous {CoinJoin} transactions with arbitrary values.
\newblock In {\em 2017 {IEEE} {Trustcom/BigDataSE/ICESS}}, pages 522--529.
  IEEE, 2017.

\bibitem{ni2022mixing}
W.~Ni, P.~Cheng, and L.~Chen.
\newblock Mixing transactions with arbitrary values on blockchains.
\newblock In {\em 2022 {IEEE} 38th International Conference on Data Engineering
  ({ICDE})}, pages 2602--2614. IEEE, 2022.

\bibitem{ficsor2021wabisabi}
{\'A}.~Fics{\'o}r, Y.~Kogman, L.~Ontivero, and I.~A. Seres.
\newblock {WabiSabi}: Centrally coordinated {CoinJoins} with variable amounts,
  2021.
\newblock Cryptology ePrint Archive, Paper 2021/206.

\bibitem{cashfusion}
J.~Fyookball and M.~B. Lundeberg.
\newblock {CashFusion}, 2020.
\newblock Protocol specification, file \texttt{CASHFUSION.md} at commit
  \texttt{57116a0} (18 June 2020) of \url{https://github.com/cashshuffle/spec}.

\end{thebibliography}
